%% file: main.tex
\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{times}

\usepackage[letterpaper,width=6in,height=8.5in,top=1.21in,headheight=15pt,headsep=20pt,footskip=31pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[authoryear,round]{natbib}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta}
\usepackage[unicode,colorlinks,bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\definecolor{linkink}{RGB}{25,65,114}
\definecolor{runningink}{RGB}{64,72,81}
\hypersetup{
  pdftitle={Exact Query Exponents for Transductive Online Learning},
  pdfauthor={Youcheng Wang},
  pdfsubject={Preprint in computational learning theory},
  pdfkeywords={transductive online learning, oracle complexity, VC dimension, mistake bounds},
  linkcolor=linkink,citecolor=linkink,urlcolor=linkink}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}
\fi
\title{Exact Query Exponents for Transductive Online Learning}
\author{Youcheng Wang}
\date{January 3, 2027}
\makeatletter
\def\ps@paper{%
  \def\@oddhead{\small\color{runningink}\itshape Exact Query Exponents for Transductive Online Learning\hfil\upshape Youcheng Wang}%
  \let\@evenhead\@oddhead
  \def\@oddfoot{\hfil\normalfont\small\thepage\hfil}%
  \let\@evenfoot\@oddfoot}
\renewcommand{\maketitle}{%
  \thispagestyle{plain}%
  \begingroup\centering
  {\fontsize{21}{24}\selectfont\bfseries Exact Query Exponents for\\Transductive Online Learning\par}
  \vspace{10pt}{\large\@author\par}
  \vspace{4pt}{\small\color{runningink}Preprint\quad\textperiodcentered\quad\@date\par}
  \endgroup\par\vspace{13pt}}
\renewenvironment{abstract}{%
  \begingroup\small
  \begin{center}\bfseries Abstract\end{center}\vspace{-3pt}\noindent\ignorespaces
}{\par\endgroup}
\newenvironment{keywords}{\par\smallskip\begingroup\small\noindent\textit{Keywords.}\enspace\ignorespaces}{\par\endgroup}
\renewcommand{\section}{\@startsection{section}{1}{0pt}%
   {-17pt plus -4pt minus -1pt}{7pt plus 1pt}{\normalfont\large\bfseries\raggedright}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}%
   {-14pt plus -3pt minus -1pt}{6pt plus 1pt}{\normalfont\normalsize\bfseries\raggedright}}
\newcommand{\sectionprefix}{}
\renewcommand{\@seccntformat}[1]{\csname #1prefix\endcsname\csname the#1\endcsname.\enspace}
\let\articleappendix\appendix
\renewcommand{\appendix}{\articleappendix\renewcommand{\sectionprefix}{Appendix~}}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\bibpunct{(}{)}{;}{a}{,}{,}
\newcommand{\EE}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\HH}{\mathcal H}
\newcommand{\KK}{\mathcal K}
\newcommand{\err}{\mathfrak M}
\newcommand{\vc}{\operatorname{VC}}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\bx}{\{0,1\}}
\newcommand{\R}{\mathbb R}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\Ent}{\operatorname{Ent}}
\newcommand{\dd}{\mathrm d}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\begin{document}
\maketitle
\begin{abstract}
In realizable transductive online learning with horizon $T$ and VC
dimension at most $d$, let $B=d\log_2(eT/d)$. For each fixed $A\ge1/2$,
guaranteeing at most $AB$ expected mistakes on every fixed input
costs $(T/d)^{(c(A)+o(1))d}$ oracle calls as $d,T/d\to\infty$.
A one-variable recursion determines $c(A)$. It falls from $1/4$ at $A=1/2$ to
between $0.08938$ and $0.08939$ at $A=1$, and is asymptotic to
$4/(\log_2 A)^2$ for large $A$. The exponent is the same for expected calls to a linear optimizer
returning the lexicographically first optimal row and for a hard cap
on one-bit feasibility calls. The recursion measures
both the difficulty of hiding successive tasks and the cost of
estimating weighted counts of shattered sets. For learners required to
handle every legal oracle reply, this answers a question of Attias,
Hanneke and Ramaswami in the negative. No budget $g(d)T^C$ with
finite $g$ and universal $C$ guarantees $O(d\log(2T))$ expected
mistakes uniformly. We also bound minimax mistakes for budgets down
to a fixed polynomial in $T$.
\end{abstract}
\begin{keywords}
transductive online learning, oracle complexity, VC dimension
\end{keywords}
\input{problem}
\input{tree}
\input{algorithm}
\begingroup
\setlength{\abovedisplayskip}{4pt plus 2pt minus 1pt}
\setlength{\belowdisplayskip}{4pt plus 2pt minus 1pt}
\input{limits}
\par\endgroup
\clearpage
\input{references}

\appendix
\input{guide}
\clearpage
\input{values}
\input{hiding}
\input{merging}
\input{potentials}
\input{estimate}
\input{endpoint}
\input{closing}
\input{budgetupper}
\input{budgetlower}
\clearpage
\input{comparisons}
\clearpage
\input{roadmap}
\end{document}

%% file: problem.tex
\section{What is a mistake worth?}\label{sec:problem}

Suppose we know the instance sequence and can optimize any linear
score over its possible labelings. With an explicit list we could
count the candidates surviving each next label \citep{kk}. How many
optimization calls recover the same mistake bound? We count calls
alone. Local computation can be arbitrarily expensive.

Consider $T=d^2$ instances and VC dimension $d$. With the class in hand
we can guarantee $\tfrac12 d\log_2(ed)$ expected mistakes, optimal to
leading order. For a hidden class, two points on our tradeoff are
\[
\begin{aligned}
 \tfrac12 d\log_2(ed)\ \text{expected mistakes}
      &\quad\longleftrightarrow\quad d^{(1/4+o(1))d}\ \text{calls},\\
 d\log_2(ed)\ \text{expected mistakes}
      &\quad\longleftrightarrow\quad d^{(c(1)+o(1))d}\ \text{calls}.
\end{aligned}
\]
Since $0.08938<c(1)<0.08939$, doubling the allowance cuts the exponent
by almost two thirds. Even then, $2^{O(d)}$ times a polynomial falls short.

\citet[Section~5]{ahr} ask whether a randomized learner using
$T^C2^{O(d)}$ queries, with $C$ independent of the class, can guarantee
$O(d\log T)$ or $O(d_{\mathrm L})$ expected mistakes, where $d_{\mathrm L}$
is the Littlestone dimension. We rule out both bounds with constants
uniform across families for learners that handle all legal reply rules.

\subsection{Model and benchmark}\label{sec:model}
The learner may be tailored to a known family of classes, here all
nonempty tables $\HH\subseteq\bx^T$ of VC dimension at most $d$,
$1\le d\le T$. This dimension is the size of a largest \emph{shattered}
set of columns, one realizing all labelings. The $T$ instances are given
in prediction order before play. The hidden table and target $y^\star\in\HH$
are fixed before the learner draws a random tape. It predicts each bit
(possibly improperly), then sees its true value. Calls may use prior replies and feedback.
Preprocessing counts. Rounds end almost surely. Local computation
and precision are unrestricted.

\lead{Two interfaces}
For any $w\in\R^T$, linear optimization returns the first row
maximizing $w\cdot y$ over $\HH$ in public lexicographic order ($0<1$). This includes
signed weighted empirical risk minimization. Adding more than
$\|w\|_1$ per agreement enforces a feasible partial labeling.
Feasibility only tests whether a partial labeling extends to a row.

\lead{Relation to the open problem}
For the lower bound the domain is $[T]$ in natural order.
Any point is queryable. Maximizing agreements once gives the feasibility
bit and, if feasible, the lexicographically first consistent row
\citep[Definitions~2.1--2.2]{ahr}.
A guarantee for all legal ERM rules must cover this one. Our upper
bound uses only the given positions, duplicating columns for repeats.

Another legal rule uses a \emph{table-dependent} row order. Traverse
the prefix tree depth first, preferring at each fork the child of
larger Littlestone dimension (ties to zero). Return the first consistent
row in this order if one exists. Query the observed prefix once per round
and predict the reply's next bit. This implements the standard optimal
algorithm \citep[Algorithm~2]{lit}. An error must lower the current
dimension $k$, or two depth-$k$ mistake trees could join under this column.
Thus $T$ calls suffice for at most $d_{\mathrm L}\le\log|\HH|$ mistakes.

\lead{Budgets}
Write $M_{\mathrm{run}},Q_{\mathrm{run}}$ for mistakes and calls.
Loss is $\sup_{\HH,y^\star}\EE M_{\mathrm{run}}$. Cost is
$\sup_{\HH,y^\star}\EE Q_{\mathrm{run}}$ or a hard cap on every run.
Expectations are over the learner on each fixed input. For each choice
of interface and cost, let $\err(T,d,Q)$ be the infimum loss at cost
at most $Q$, and $Q_A=Q_A(T,d)$ the infimum cost at loss at most $AB$.
With binary logs,
\[
 R=T/d,\quad L=\log R,\quad D=dL,\quad B=d\log(eR),\quad
 F_d(T)=\sum_{j=0}^d\binom Tj .
\]
The minimax expected loss $M_\infty$ with the table given satisfies
\begin{equation}\label{eq:benchmark}
 \tfrac d2\lfloor\log(1+R)\rfloor\le M_\infty
     \le\tfrac12\log F_d(T)\le B/2 .
\end{equation}
For the lower bound take $h=\lfloor\log(1+R)\rfloor$ and $d$ independent
threshold chains with $2^h$ cuts on $2^h-1$ positions each. Pad with zeros.
In breadth-first balanced binary search a uniform cut gives one fair
comparison per depth given the past, since earlier off-path answers are determined.
For the upper bound use \eqref{eq:rand} on surviving row counts and
Sauer--Shelah \citep{sauer,shelah}. See \citet[Theorem~6]{bp} for the
exact finite-expert value.

\subsection{The query exponent}\label{sec:exponent}
Put $f(c)=\tfrac12 cW(1/c)$ for $c>0$. Each recursive argument drops by at least one.
\begin{equation}\label{eq:bellman}
 W(z)=
 \begin{cases}
 z & 0\le z\le4,\\
 \displaystyle\max_{1\le p\le\sqrt z}
     \{W(z-p)+W(z-z/p)\} & z>4.
 \end{cases}
\end{equation}

\begin{theorem}[Exact query exponents]\label{th:fixed}
For each fixed real $A\ge1/2$, as both $d$ and $T/d$ tend to infinity,
\begin{equation}\label{eq:fixed}
 \lim_{\min\{d,T/d\}\to\infty}\frac{\log(2+Q_A)}{d\log(T/d)}=c(A),
 \qquad\text{or equivalently}\qquad Q_A=(T/d)^{(c(A)+o(1))d}.
\end{equation}
This holds for both interfaces and both cost conventions, with VC
dimension at most $d$ or exactly $d$.
\end{theorem}
Here $c(1/2)=1/4$. For $A>1/2$, $c(A)$ is the unique $c\in(0,1/4)$
with $f(c)=A$. The lower bound permits full-row optimization with
expected cost. The upper bound uses feasibility bits under a hard cap
and attains $B/2$ at $A=1/2$. The slack in \eqref{eq:benchmark} matters.
We do not determine the cost of attaining $M_\infty$ exactly.
Any fixed $A<1/2$ is eventually infeasible. The joint limit allows any
relative growth rate and gives no leading coefficient at fixed dimension.

One consequence for $q=\log(2+Q)$ follows by bracketing with fixed
multiples (Appendix~\ref{app:finish}). In this joint limit, $q/D\to c>0$
implies $\err(T,d,Q)/B\to f(c)$, with $f(c)=1/2$ for $c\ge1/4$.
If $q/D\to0$ the ratio diverges.

\begin{corollary}[Dimension-dependent budgets]\label{cor:ahr}
No budget $g(d)T^C$ with finite $g\ge0$ and universal $C\ge0$ guarantees
$O(d\log(2T))$ or $O(d_{\mathrm{L}})$ expected mistakes uniformly.
This answers the first open problem of \citet[Section~5]{ahr} in the
negative for learners required to handle every legal oracle reply.
\end{corollary}
\begin{proof}
Let $d\to\infty$, $T\ge\max\{2,d^2,g(d)\}$ and $Q=g(d)T^C$.
Then $q+\log(2T)\le(C+4)\log T$ and $L\ge\tfrac12\log T$, so $q=o(D)$.
For each fixed integer $k\ge2$, the depth-$k$ construction in
Appendix~\ref{app:transfer} gives $\err/D\ge2^{k-2}-o(1)$ without optimizing the splits.
Thus $\err/B\to\infty$ since $B/D\to1$.
Independently, the lower bound in Theorem~\ref{th:vc} gives
\[
       \err/B\ge 2^{\Omega_C(\min\{\log T,\sqrt d\})}.
\]
The exponent is $\Omega_C(\sqrt d)$ if $T\ge2^{\sqrt d}$.
Also $d\log(2T)=O(B)$ and $d_{\mathrm L}\le\log|\HH|\le B$
by counting paths \citep{lit}. Appendix~\ref{app:calibration} proves \eqref{eq:fixed}
even on one public triple $(d,d_{\mathrm L},|\HH|)$ per $(T,d)$.
\end{proof}

\subsection{What the recursion predicts}\label{sec:examples}

Splitting once at $p=\sqrt z$ and stopping gives $2z-2\sqrt z$ for
$z\ge4$, suggesting $c(A)=(1-A)^2$ for $1/2\le A<1$. This is exact from
$1/2$ through a first transition $A_*\in(0.59979,0.59980)$.
Already at $A=3/5$, take $z=25/4$. A balanced split leaves both
children below 4. Splitting instead at $p=2$ leaves one child of
area $17/4$, which can split again. The gain is $33/8-\sqrt{17}>0$, so $c(3/5)>4/25$.
Optimizing the first split in isolation misses the next opportunity.

The function $c(A)$ is continuous, strictly decreasing and convex.
Taking $A\to\infty$ \emph{after} the joint limit gives
$c(A)(\log A)^2\to4$. One can compute arbitrarily tight rational
enclosures of $c(A)$ given such access to $A$. Appendix~\ref{app:value}
also certifies the numerical example at $A=1$.

\lead{Other query scales}
When $q=o(D)$, how fast does $\err/B$ diverge?
\begin{theorem}[General budgets]\label{th:vc}
For an absolute $C_0$ and every $Q\ge(2T)^{C_0}$,
\begin{equation}\label{eq:vc}
 \log\left(1+\frac{\err(T,d,Q)}{B}\right)
      \asymp 1+\min\{\log(eR),\sqrt{B/q}\}.
\end{equation}
This holds for all $1\le d\le T$ under each oracle, cost and
dimension convention of Theorem~\ref{th:fixed}. The comparison constants are absolute.
With $q+\log(2T)$ replacing $q$, the lower bound holds for all $Q\ge0$.
\end{theorem}
For $d=\lceil\log T\rceil$ and $Q=T^C$ with fixed $C>C_0$, even after
dividing by $B=\Theta(\log^2 T)$, the loss is
$2^{\Theta_C(\sqrt{\log T})}$. Section~\ref{sec:limits} explains the scale.

\subsection{Related work and proof map}\label{sec:related}

See \citet{hms,chms} for known classes. \citet[Section~4]{ahr}
enumerate all rows in $O(T^{d+1})$ feasibility calls and improve on this
for special families. \citet{li} studies reply rules for hidden orders.

For $\log N=\lfloor T^\beta\rfloor$ and fixed $0<\beta<1$,
\citet[Theorem~1.1 and Remark~7.1]{wu} gives a sharp polynomial-query rate
for optimization over $N$ rows. His $\Omega(\sqrt{T\log N})$ lower bound
allows $2^{T^{\beta-\epsilon}}$ calls for fixed $0<\epsilon<\beta$.
Those hard tables have VC dimension $\Theta(\log N)$, so enumeration
fits $T\,2^{O(d)}$ calls \citep[Sections~9--10]{wu}.
For Wu's construction at $\log N=\Theta(\log^2 T)$ in Theorem~8.1(b)
we get dimension $(1-o(1))\log N$ by accumulating shattered sets
on disjoint blocks. Lowering the comparison dimension alone can expose
the prefix under a uniform mask (Appendix~\ref{app:contrast}).
We change both the comparison law and the embedding.

\lead{Proof map}
Fix $0<c<1/4$. At log budget $cD+o(D)$, both routes give loss
$(cW(1/c)+o(1))D/2$. See the \hyperref[app:map]{diagram and two-level example} on p.~\pageref{app:map}.
\begin{center}
\begin{tabular}{@{}lll@{}}
\S\ref{sec:tree} & Hide successive tasks & $\longrightarrow$ add their search depths.\\
\S\ref{sec:algorithm} & Price weighted counts & $\longrightarrow$ bound the initial log potential.\\
\S\ref{sec:sampling} & Estimate these counts & $\longrightarrow$ pay once for the whole recursion.
\end{tabular}
\end{center}
Section~\ref{sec:limits} treats the half target and vanishing exponents.
For proof dependencies see p.~\pageref{app:guide}.

%% file: tree.tex
\section{A tree of hidden prediction tasks}\label{sec:tree}

At dimension scale $xd$ we use length $\Theta(dR^y)$ for hiding and
entropy rate $y$ for prediction. Each child keeps one full side. Read the two
overlapping rectangles in opposite orders.
\begin{equation}\label{eq:split}
 \begin{array}{@{}l@{\quad}ll@{}}
 (x,y),\quad st=c & (x-s,y) & (x,y-t)\\
 \midrule
 \text{Hide (\S\ref{sec:tree})} & \text{1. Reserve }sd\text{ dimensions}
               &\text{2. Thin by }R^{-t}\\
 \text{Predict (\S\S\ref{sec:algorithm}--\ref{sec:sampling})} & \text{2. Reuse length }x-s
                 &\text{1. Pay }t\text{ per unit mass}
 \end{array}
\end{equation}
\lead{One split, read twice}
A leaf runs $xd$ searches of depth about $yL$, costing about $xy$
in units of $D/2$ mistakes by \eqref{eq:benchmark}. Splitting the unit square
gives areas $1-s$ and $1-c/s$. In the merge problem
(Section~\ref{sec:algorithm}), concentrate unit mass into length $s$,
pay $c/s$ and restore density one on the released $1-s$.
Either way, with just one split,
\[
       \max_{c\le s\le1}\{(1-s)+(1-c/s)\}=2-2\sqrt c
             \qquad (0<c\le1/4).
\]
\lead{Further splits}
The best total leaf area is $V_c(x,y)=cW(xy/c)$.
In units of $c$ the parent area is $z=xy/c$ and the decrements
are $p=sy/c$ and $z/p$, each at least one. Stop at $z\le4$,
where their sum is at least $z$. Above 4 a balanced split beats
stopping and we can choose an optimal split with $1<p\le\sqrt z$,
so $s<x/2$ and $t<y$ (Appendix~\ref{app:value}).

In Section~\ref{sec:examples}, $c=4/25$ and $p=2$ give $s=8/25,t=1/2$.
On the released $x=17/25$ take $s'=\sqrt{cx}$. The second merge costs
$cx/s'=s'$. Total mass less fees equals the three leaf areas combined,
$1+x+(x-s')-(1/2+s')=1/2+2(x-s')>6/5$.

\subsection{Concealing the second task}

Fix $0<\gamma<\kappa<\alpha<c$ and cap the learner at $K=\lceil
2^{\kappa D}\rceil$ calls. Use the join of \citet[Lemma~5.2]{wu}
with fresh comparisons replacing the fixed public set.
Given the incoming mask, the left table--target pair $(G,u)$, the
embedded right pair $(F,z')$ and $C$ are independent. Draw $C$ as
$M=\lceil2^{\alpha D}\rceil$ i.i.d.\ words from a law $\mu$ specified below. Present
\[
              (G\times C)\ \cup\ (\{u\}\times F)
                      \qquad\text{with target }u\Vert z'.
\]
A right pattern missing from $C$ could expose $u$ before play.
Compare with a reference run using $G\times C$ through the last left
prediction, then the true table. Give true feedback and define defaults
on impossible histories. On the left, one call to $G$ per query suffices.
On the right, simulate the left reference history independently of
the right child and compare branches with one call to that child.

\lead{The first strict improvement}
A perturbation on the entire binary cube implements the public tie rule.
At the first reply difference the queries still agree, so a word in $F$
must strictly improve on $C$ for the right score, since $u\in G$. This improvement
could first happen earlier, even with identical replies. For example,
with $G=\{0,1\},u=0,C=\{0\},F=\{1\}$ and scores $2y_1+y_2$
then $-2y_1+y_2$, the full reply first differs on the second query,
but the right bit already improves on the first.

Through the last left prediction (including preprocessing), let $A_j$
be the right words beating $C$ on reference query $j$. Then
$\EE\mu(\bigcup_j A_j)\le K/(M+1)$. Hold out a uniform index among $M+1$ draws. Until its first improvement the augmented run agrees with the
deletion run. The omitted index must then win uniquely, possible for
at most $K$ indices. At the first improvement by $F$, its winner lies in
$A_j\setminus\bigcup_{i<j} A_i$. If its density for each fixed strict score
has $L^v(\mu)$ norm at most $D_0$, H\"older on these disjoint sets
and Jensen give discrepancy at most $D_0 K/(M+1)^{1-1/v}$
(Lemma~\ref{size:exchange}).

\lead{Two random supports}
For a right child of length $n$, allocate $\lceil4v^2nR^t\rceil$ positions.
Draw a uniform $4v^2n$-set and within it a uniform pool of $4n$.
The incoming mask is the last enclosing flip restricted to this node,
initially zero. Keep the first $n$ pool positions where it vanishes.
If too few qualify, use the first $n$ in the pool and record failure.
Only now draw a fresh fair mask on the $4v^2n$-set, passing its
restriction to the kept slots to the child. Embed there in order,
pad with zeros and apply the mask to the embedded rows and target.
Draw comparisons independently from $\mu$, fair bits on fresh supports
of size $4v^2n$ and zeros elsewhere.

Fix the incoming mask, support and pool. Induction makes each of
at most $2^{C_1D}$ indexed words uniform on the support, even on
fallback ($C_1$ independent of $v$). Thus the winner's density is
at most $2^{C_1D}$. A separate joint fact localizes it to the pool.
The child never sees the fresh bits outside the pool, so they add
a common score independent of all pool patterns. For even $v$, averaging
over the pool yields $D_0\le2^{C_1D/v}$ \citep[cf.][Lemma~3.1]{wu}.
A Fourier term on $j$ bits vanishes unless all are in the pool,
saving $v^{-2j}$ in the squared average to pay for two norm bounds
in \eqref{eq:momentmix}. Take $v$ large and fixed for $o(1)$ discrepancy.
On a path the right turns expand length by $O(R^{\sum t})$ and the
leaf has $y+\sum t=1$. Shortening each search by a constant suffices.

\subsection{Reusing dimension along the right branch}

A comparison has ones on any specified $k$ bits with probability at
most $R^{-tk}$. Since $st=c>\alpha$, with high probability
$\vc(C)<r=\lfloor sd\rfloor$ and on \emph{every} set of at most
$d+1$ bits only constantly many comparisons have $r$ or more ones.
Shattering needs $r$ distinct single-zero witnesses. For the second
claim we pay $2^{D+o(D)}$ sets against $2^{-(c-\alpha-o(1))D}$ per
independent witness.

Challenge $k+1$ positions at a node of rank budget $k$ (initially $d$).
If more than $k-r$ lie on the left, descend left with $k-r+1$ of them. Otherwise
a single left or filler bit, if available, can rule out the special
branch. Impose a missing pattern on $r$ other right bits to exclude $C$.
The hard case is a challenge entirely on real right slots. Adding
dimensions here would charge rank twice. Instead record $C$ and
descend right with all challenged positions.

With high probability all screens succeed since each incoming mask
is zero or i.i.d.\ fair before conditioning. Earlier flips then vanish
on each recorded challenge. Keep root coordinates even for bits
dropped later. At $i$ we record $x_id+O(1)$ bits. At termination $j$
fix at most $s_jd+O(1)$ bits (two at a leaf, $s_j=0$).
As $s_i+s_j<x_i$, prescribe enough ones to leave only constantly
many competitors per record, with $\Omega(d)$ common free bits to
defeat them all. The all-right leaf witnesses equality.

The reference losses add on designated search paths for every fixed
incoming mask, even on fallback. Discarding bad draws and removing
the cap at expected cost at most $2^{\gamma D}$ lose $o(D)$ there
by the failure bound and Markov. Thus some fixed legal input forces
$(f(c)-o(1))D$ expected mistakes (Appendix~\ref{app:tree}).

%% file: algorithm.tex
\section{Predicting from weighted counts}\label{sec:algorithm}

Our goal at log cost just above $cD$ is loss near $\tfrac12 cW(1/c)D$.
Let $V$ be the surviving rows and $V_i$ those with next bit $i$.
Suppose $\Phi$ is zero on the empty version, at least one otherwise,
and $\Phi(V_0)+\Phi(V_1)\le\Phi(V)$. Predict a forced bit exactly.
Otherwise predict one with probability
\begin{equation}\label{eq:rand}
           \left[\tfrac12+\tfrac14\log\frac{\Phi(V_1)}{\Phi(V_0)}
           \right]_{[0,1]} .
\end{equation}
For true bit $i$ the expected loss is at most
$\tfrac12\log(\Phi(V)/\Phi(V_i))$ by the arithmetic--geometric mean
inequality. Summing leaves two tasks. We must bound the initial log
potential by roughly $cW(1/c)D$ and afford estimates on both sides
at each step.

The family $\KK$ of sets shattered by $V$ is a down-set (closed under
subsets) of rank (maximum size) at most $d$. Membership costs at most $2^d$
feasibility calls. A set shattered on both sides extends by the prediction
position in the parent. Thus $|\KK|$ works \citep{hw24,hw26},
as in the proof of Lemma~D.8 of the latter.

\lead{Why change the count}
With feasibility alone, estimating $|\KK|$ within any fixed factor
above one with probability at least $2/3$ per input has query exponent $1/4$.
For any nonempty down-set $\mathcal D$, the table
$\{\one_S:S\in\mathcal D\}$ shatters exactly $\mathcal D$. The all-ones
trace forces membership and subsets supply every trace. A partial
labeling extends iff its positive set belongs to $\mathcal D$.
Thus Appendix~\ref{app:countlower} applies even at exact dimension $d$.
For $A>1/2$ we trade a larger initial potential for cheaper estimates.

\subsection{Why concentrating weights has a price}

Let $N_j$ count $j$-sets in $\KK$, with $j,N_j,L>0$. Suppose we retain
each with probability $2^{-jLy}$. For $j=sd$ and $\log N_j=jLr$, the initial
target $N_j2^{-jLy}\le2^{cD}$ requires
\begin{equation}\label{eq:intuition}
                          y\ge r-c/s .
\end{equation}
The block has entropy rate $r$ and uses a fraction $s$ of the rank bound $d$.
Weight assigned here should earn at least $r-c/s$ per unit to help
pay for estimation.

\lead{The merge problem}
On length $x$, start with density one. Concentrate mass $M$ from
any pieces uniformly into length $s$ at most their total length,
paying $cM/s$. Released length returns to density one. Rearrangement
and resets to one are free. Maximize $y$ times the final mass less
total fees. A splitting tree achieves $V_c(x,y)$.
First play on $(x,y-c/s)$ and merge the output into length $s$.
Holding it to the end at rate $y$ nets $y-c/s$ per unit after fees.
Play on the released $(x-s,y)$ next, as in \eqref{eq:split}.

\lead{A supporting line forces a split}
Why could many overlapping merges not earn more? Number them in
time order, ending with collection at $n$. Output $i<n$ has length
$s_i$, of which $e_{ij}$ goes next to $j>i$ without a reset.
Compute nonnegative values per unit input mass backwards.
\[
         v_n=y,\qquad s_iv_i=\Big(\sum_{j>i}e_{ij}v_j-c\Big)_+,
               \qquad B_i=\sum_{h\le i}v_h .
\]
At step $j$ price each unit of fresh length at $v_j$. If all space
were free at every step this would give $xB_n$. But each unit of length
carried from $i$ to $j$ displaces fresh inputs at $i+1,\ldots,j$,
costing $B_j-B_i$. Drop zero prices in this bound. Since $\sum_{j>i} e_{ij}\le s_i$, each
surviving output needs $\sum_{j>i}e_{ij}(v_j-v_i)\ge c$.
Thus its space costs at least $c$ divided by the steepest forward
slope $\sigma_{ij}=(v_j-v_i)/(B_j-B_i)$. The return is bounded by
\[
                    xB_n-c\sum_{i<n}1/\max_{j>i}\sigma_{ij}.
\]

If any earlier price survives, minimize $\sigma_{in}$ over $i<n$.
All points $(B_j,v_j)$ lie on or below the line through $i,n$.
From any earlier point the slope to $i$ is at least $\sigma_{in}$,
and from $i$ no later slope exceeds $\sigma_{in}$. Thus cutting
at $i$ preserves all earlier maximum slopes.
The bound deducts $s(B_n-B_i)$ at $i$, with $s=c/(y-v_i)$.
Actual occupancy can cost more. This deduction leaves length $x-s$
for the suffix and rate $v_i=y-c/s$ at the end of the prefix. If $s\ge x$ the suffix pays nothing positive.
Otherwise this is \eqref{eq:split}. Induction gives the upper bound
$V_c(x,y)$ (Lemma~\ref{lem:merge}).

\subsection{Two potentials and a change of order}

For prediction we put high weights first. This order lets us
discard a small tail when sampling. For the cost proof we must
merge all remaining weights, even if the result exceeds the
preceding weight. We drop the order restriction in a second
potential. Only at the root must the two logs be close.

Fix $m\ge2$ and $0<\eps<1/4$. Use $m$ slots of length $1/m$, each for
$h=\lceil d/m\rceil$ coordinates. Put $D'=mhL$. A word lists densities
after whole-slot merges. For example, merging three unit slots into
two gives two letters $3/2$ for a single fee $3c/2$. The released slot
carries a one. A prefix $\alpha$ costs the least fee $b_\alpha$ for any
completion. Bounds at price $c/2$ let us retain a finite list
(Appendix~\ref{app:dictionary}). With $l=m-|\alpha|>0$
slots left, appending $w$ costs $b=b_{\alpha w}-b_\alpha$ and gives
power $\omega=w+\eps l/m$.

\lead{What to estimate}
For $U\in\KK$ let $\KK_U=\{S:S\cap U=\varnothing,\ S\cup U\in\KK\}$.
Each short block ends the path, giving $N_{<h}=\sum_{j<h}N_j$ choices.
A full block opens a subproblem. Thus
\begin{equation}\label{eq:potential}
 P_\alpha(\KK)=\sum_w 2^{-D'b}
 \left(N_{<h}+\sum_{|U|=h,\,U\in\KK}
                 P_{\alpha w}(\KK_U)^{1/\omega}\right)^\omega .
\end{equation}
Set $P=0$ on empty families and $P=1$ at nonempty leaves.
Appending a one is free, so the empty short block guarantees
$P\ge1$ on nonempty input.
The \emph{actual} $P$ for prediction uses only nonincreasing words,
so powers drop by at least $\eps/m$. The split inequality follows by
induction and the reverse triangle inequality for nonnegative vectors
in $\ell_{1/\omega}$. Extend any short block common to both sides by
the prediction position for one copy (Lemma~\ref{lem:split}).

\lead{How to pay for estimation}
The \emph{comparison} potential $P_\alpha^*$ keeps the block choices in
\eqref{eq:potential} but allows any retained suffix, even if a letter exceeds the preceding one. We use $z=\log P_\alpha$ and
$z^*=\log P_\alpha^*$ only in the analysis of nonempty states. For
a nonterminal prefix define $G_\alpha(y)$ as the largest
$hLy\sum\omega-D'\sum b$ over comparison suffixes, and $Y_\alpha$ as
its concave inverse. All slopes of $G_\alpha$ are at least $lhL$,
so $Y_\alpha$ is $1/(lhL)$-Lipschitz. The merge bound gives
$G_\varnothing(1)\le D'(V_c(1,1)+\eps)$. With
$E=d+\log(2T)=o(D')$ we have
\begin{align}\label{eq:three}
 z^*&\le G_\alpha(1)+O_*(E),\qquad
 z^*-z=O_*(E)\ \text{at the root},\nonumber\\
 \log N_j-jLY_\alpha(z^*)&\le(c+\eps)D'+O_*(d)
                     \quad (j=h,2h,\ldots,lh,\ N_j>0).
\end{align}
Constants in $O_*$ may depend on the design. These bounds control
initial loss, root cost and sampling at \emph{every} prefix.
The last relaxes \eqref{eq:intuition} to log budget $(c+\eps)D'+O_*(d)$.

\lead{Why order is cheap at the root}
Expand log sums by maximizing expected log weight plus entropy.
Fixing letters and last block size costs $O_*(\log(2T))$ by the chain
rule. Each block earns $\omega$ times its conditional entropy,
at most $\omega(hL+O_*(d))$, giving the first bound.

Sort letters and conditional entropies separately in
decreasing order. All permutations of a near-optimal word survive
at the same fee. A subtuple's joint entropy dominates the sum of its
old conditional entropies by dropping conditioning in the original
order. Permute the blocks. If a short $k$-block moves forward, fill it
uniformly from the new last block. Given the old tuple, each affected
prefix gains $\log\binom hk$ bits. Locating the old $k$ elements costs
at most as much in reverse. Thus prefix entropies dominate the
sorted partial sums. Summation by parts gives the second bound
(Appendix~\ref{app:entropy}).

\lead{Pricing a prefix}
For $j=kh$ set $s=k/m$, $r=\min\{1,(\log N_j)/(jL)\}$, losing
$O_*(d)$ bits. For $r>c/s$ optimize the \emph{whole} suffix at
rate $r-c/s$ without perturbations. Merge its weight sum $S$ into $k$
slots. Split a uniform legal $j$-set deterministically. Its entropy
$\log N_j$ now gets weight at least $S/k$. After the extra merge fee
this contributes at least $hLrS-D'cS/k=hL(r-c/s)S$, enough to
match the original suffix. Including perturbations gives
$Y_\alpha(z^*)\ge r-c/s-\eps$ (Lemma~\ref{lem:price}), trivial for $r\le c/s$.

\lead{Why \eqref{eq:three} needs $z^*$}
Set $m=4,d=4h,c=1/64,\eps=1/8$.
Take all sets of size at most $2h$ plus all subsets of a fixed $d$-set.
Choose letter 1 and a first $h$-block disjoint from that set. At
$\alpha=(1)$ the residual family consists of all sets of size at most $h$
off the block. In $P$ only ones can follow and a full block leaves
value one. Thus $z=(35/32)\log F_h(T-h)\le(35/32)hL+O(d)$.
The free suffix of ones gives $G_\alpha(y)\ge3hLy$, so
$Y_\alpha(\lceil z\rceil)\le3/8$ eventually. Yet $N_h=\binom{T-h}h\ge2^{hL}$, so
\[
 \log N_h-hLY_\alpha(\lceil z\rceil)\ge10D/64,\qquad
                      (c+\eps)D'=9D/64.
\]

\section{One budget for a recursive estimate}\label{sec:sampling}

We estimate $P$ by sampling at several scales. We ask two questions
about the same run without budget checks. Does it give an accurate
answer? Can we afford to finish it? The cost argument uses $P^*$.
Only at the root do we need the two logs close.

\lead{The algorithm}
Choose $E=o(\sigma)$, $\sigma=o(\tau)$ and $\tau=o(D')$. Set
$\mathfrak C=(c+\eps)D'$ and allow $H=2^{\lceil hL+\mathfrak C+\tau\rceil}$
membership tests per root estimate. Store the result of testing
$\varnothing$ as the exact nonemptiness bit. Return numerical zero
on empty input or if the next test would exceed $H$.
For large $d,R$, Proposition~\ref{prop:est} gives relative error at most
$4T^{-4}$ with probability at least $1-T^{-3}$ on every nonempty input.

In the unrestricted run guess the scale $2^z$ at each nonempty state.
Try integer $g$ from $\max(g_0,p_0)$ down to a log floor $p_0$,
initially zero. Here $g_0$ is a public upper bound on $z^*$.
At each $g$ take the median of $2T^2+1$ fresh trials. Return it if
it reaches $2^g/3$ or the floor has been reached. Call $g$ \emph{safe}
if $g\ge z$. Only the analysis uses this test.

\lead{One trial}
List legal blocks of size at most $h$ by enumeration. With one slot
left compute \eqref{eq:potential} and clip at $2^g$. Otherwise for each letter
$w$ and each legal full block $U$, write $X=P_{\alpha w}(\KK_U)$ and use
\[
 X^{1/\omega}=1+\sum_{p\ge1}d_p(X),\qquad
 d_p(X)=\min(X,2^p)^{1/\omega}-\min(X,2^{p-1})^{1/\omega}.
\]
Start the inner sum at $N_{<h}+N_h$. At a safe guess this entire
sum, including all increments, is at most $Z=2^{(g+D'b)/\omega}$
by \eqref{eq:potential}. Each increment is at most $2^{p/\omega}$.
For each letter independently sample pairs $(U,p)$ for $1\le p\le p_w$ with probability
\[
          \pi=\min(1,J\,2^{p/\omega}/Z)
                     \quad\text{rounded up to a power of two},
\]
where $J$ is a large polynomial. For every selected pair call the
child with floor $p$ and add $d_p(\widehat X)/\pi$ using the rounded
probability. The floor relaxes accuracy for small $X$. Even a zero increment
can cost a call, since we know $U$ is legal but cannot see $X$
before recursing. Combine as in \eqref{eq:potential} and clip to
$[0,2^g]$ (Appendix~\ref{app:algorithm}).

\lead{Where to stop sampling}
Let $y_w$ solve $hL\omega y_w-D'b+G_{\alpha w}(y_w)=g$.
Then $y_w\ge Y_\alpha(g)$. Stop at
$p_w=\lceil G_{\alpha w}(y_w)+\sigma\rceil$.
The same exchange of blocks now controls the cutoff. At a safe
guess, omitted mass above $Z/T^a$ for fixed
$a>0$ would give a near-optimal path law by drawing the first block
proportionally to $X^{1/\omega}$ among those with $\log X>p_w$.
Fix its letters and last block size. Transposing the first block with
one of higher conditional entropy gains at least $\eps/m$ times their
entropy gap. Thus no entropy exceeds the first, $H_1$, by more than
$O_*(E)$. The suffix then earns at most $G_{\alpha w}(H_1/(hL))+O_*(E)$.
In particular
\[
        g\le\omega H_1-D'b+G_{\alpha w}(H_1/(hL))+O_*(E).
\]
Comparing with the equation for $y_w$ gives $H_1\ge hLy_w-O_*(E)$.
But $Z$ allows fewer than $2^{hLy_w-\sigma/\omega}$ such blocks,
contradicting this entropy bound (Lemma~\ref{lem:tail}).

\lead{Accuracy without any budget check}
At depth $t$ aim for error $4\eta_t\max(P_\alpha,2^{p_0})$,
where $\eta_t=T^{-4(t+1)}$. A child meeting this target with floor $p$
has error at most $\delta\max(X,2^p)$, $\delta=4\eta_{t+1}$. Hence
\[
 d_p((1-4\delta)X)\le d_p(\widehat X)\le d_p((1+4\delta)X).
\]
For $X\ge2^{p-2}$ use monotonicity. Otherwise all three vanish on
child accuracy. Child estimates can be biased. At a safe guess sample
both deterministic bounds with the same coins, \emph{without}
conditioning on child accuracy. Their expectations telescope, giving bias $o(\eta_t)Z$ including the cutoff.
Random terms ($\pi<1$) are bounded by $Z/J$, so variance is at most
$2Z^2/J$. Chebyshev gives error $o(\eta_t)Z$ with high probability.

Preassign coins. At each safe guess a majority controls both sums
for all letters except with probability $\exp(-\Omega(T^2))$, beating
$2^{O_*(T)}$ call addresses. Induct from the leaves. The two sums
enclose the computed one on good trials. Rescaling by $Z$, clipping
and taking powers gives median error at most $\eta_t2^g$ by Lipschitz
continuity. Continuing keeps the next guess safe. Early return gives
$2^g<4P_\alpha$ (Appendix~\ref{app:conf}).

\lead{Paying for the recursion}
Charge unrestricted work $Q'$ by $\mathcal R(Q')=\EE\min(1,Q'/H)$.
For one trial at $g$, then a call with floor $g$, safe or not, up
to $2^{O_*(\sigma)}$ factors,
\[
 \mathcal R(Q')\lesssim
 \sum_{u=0,h,\ldots,lh} N_u\,2^{-uLY_\alpha(g)-\mathfrak C-\tau}
                   +2^{(z^*-\tau-g)/\bar\omega}.
\]
The sum pays for unions and enumeration. By \eqref{eq:three} it is small
at $g=z^*$. At $g=\lceil z\rceil$ the four-slot example gives at least
$2^{D/64-\tau}$ from $u=h$ alone. This rules out the substitution in
the sum bound. It gives no lower bound on calls. The last term pays for
large comparison values. Both use the margin $\tau$. Here $\bar\omega$ is the incoming
power (ceiling of the maximum at the root). Sum trials at guesses
$\ge g$ by subadditivity and monotonicity.

\lead{One edge}
Write $v=\log P^*_{\alpha w}(\KK_U)$. A fresh child tape lets us
multiply its charge by $\pi\le 2J\,2^{p/\omega}/Z$. Its last term
uses precisely the incoming power $\omega$, so
\[
      2^{p/\omega}\,2^{(v-\tau-p)/\omega}=2^{(v-\tau)/\omega}.
\]
On the first edge of the four-slot example, $w=1$ and $\omega=9/8$.
Raising $p$ by nine multiplies the sampling bound by $256$ and divides
the child term by $256$. Dividing by $Z$ and summing over $U$ gives
at most $2^{(z^*-\tau-g)/\omega}$ by \eqref{eq:potential} for $P^*$.
Clip at one \emph{before} switching to $\bar\omega\ge\omega$.
Below one this only increases the bound, giving the parent's last term.

For $p\le v$ the child's sum, clipped first, is
$\lesssim\min(1,2^{v-\tau-p})\le2^{(v-\tau-p)/\omega}$ by
\eqref{eq:three} and the inverse slope bound. For $v<p\le p_w$,
$p/\omega-uLY_{\alpha w}(p)$ is convex. At $v$ the same bound works.
At $p_w$ use $2^{p_w/\omega}/Z\le2^{-hLy_w+O(\sigma)}$ and
$Y_{\alpha w}(p_w)\ge y_w\ge Y_\alpha(g)$. Counting the
$\binom{h+u}h$ splits of each union recovers the parent's sum at
$h+u$ (Appendix~\ref{app:bill}).

\lead{The root}
On the joint majority event $\mathcal G$ for all safe guesses, we stop
by $a=\lceil z\rceil$. A copy with root floor $a$ on the same tape
then has the same uncapped cost $Q'_a$. Thus
\[
 \PP(\text{abort or inaccurate root estimate})
        \le\PP(\mathcal G^c)+\mathcal R(Q'_a).
\]
By \eqref{eq:three}, $z^*-a\le O_*(E)$ and the sum is small. The copy's
charge over \emph{all} tapes is $2^{-\Omega_*(\tau)}$
(Appendix~\ref{app:couple}).

%% file: limits.tex
\section{Two limits of the method}\label{sec:limits}

\lead{With slack}
For $A>1/2$ and $\gamma>c(A)$ choose $c(A)<c<\min(\gamma,1/4)$
then $\eps,1/m$ small with $c+\eps+1/m<\gamma$, $V_c(1,1)+\eps<2A$.
Use fresh estimates in \eqref{eq:rand}, guessing fairly on a zero estimate
when both labels are feasible. Across all rounds this adds $O(T^{-2})$
mistakes in expectation and conversion costs $O(E)$ log calls (Appendix~\ref{app:finish}).

\lead{Hitting the half target}
At $A=1/2$ our bound has no slack for perturbed powers. Count $\KK$ directly
with per-trial caps. At a size guess $H\ge|\KK|$ seek $k$-sets in
$h$-blocks (last possibly shorter). Sample before testing. A raw tree
reaches each legal history of size $j$ with probability about $H^{-j/k}$.
Expected tests from $j$ to $j'$ including failures are at most
\[
  m^d\binom{T}{j'-j}\min\left\{\binom Tj,H\right\} H^{-j'/k}
       \le 2^{j'(1-j/k)L+O_m(d)} .
\]
Since $j'(1-j/k)\le k/4+h$, arbitrarily large fixed $m$ gives the quarter.

Assign each set to the first eligible history, if any, among \emph{all}
block orders \citep[cf.][Definitions~4.2--4.3]{ers}. Taking the first
hit would bias the count. Eligibility tests estimated completion counts
at nonempty proper block prefixes. With accurate entries this bounds
true counts by $2^{o(D)}H^{1-j/k}$ and at most $o(H)$ sets lack such
orders. Prune hypothetical exceptions until local counts are
representative, then repeatedly append the rarest next coordinate.

Each trial uses independent groups of raw trees, one per size per group.
They share an independent dictionary keyed by union, queried only after
complete hits. Paths draw fresh coins after diverging, even at equal
unions. At most $m^d$ histories per set give at most $m^d$ expected
hits per group. Fix the dictionary with bad entries corrected for analysis.
For $j$ elements in the longest shared prefix of whole blocks, the
completion bound offsets $H^{j/k}$ joint inclusion inflation.
Charge inaccurate lookups separately (Appendix~\ref{app:count}).
Stirling's gap below $B/2$ absorbs the prediction error in excess of
$\tfrac12\log F_d(T)$.

At fixed uniformity $k$, \citet[Theorem~1]{dlm} get vertex exponent
$\lfloor k^2/4\rfloor/k$ for hyperedge counting by unit-cost independence tests.

\lead{When the exponent tends to zero}
For bounded $L$ use \eqref{eq:benchmark} and trivial prediction.
For large $L$ put $a\asymp q+\log(2T)+d/L$ and take depth $p$ a small
multiple of $\sqrt{dL/a}$ when this diverges. Use order $d/p$
dimensions per level. Hiding behind $2^a$ comparisons needs
$O(p+ap^2/d)$ log expansion, with $d/L$ controlling the linear term.
Embeddings keep the log second moment of the winner density at $O(a)$.
Each of $2^p$ leaves costs $\Omega(B)$ mistakes (Appendix~\ref{app:smalllower}).

For the upper bound test $O(\log(2T))$ shared patterns and both
constants. A path adds order $d/p$ points or raises sampling density.
Retry failed root trials up to a cap. Overload succeeds with $\bot$ at
maximum weight. Timeouts and $\bot$ vote arbitrarily. A completed set
votes for the unique surviving bit if any. With high probability the
tests preserve extension and $O(d)$ rank. On this event each wrong
normal vote loses the set or extensions containing the prediction
position. Fractional powers transmit a $2^{-O(p)}$ fraction of relative
loss to the root. Appendix~\ref{sec:path}
gets $B\,2^{O(p)}$ expected mistakes in $2^{O(\log(2T)+B/p^2)}$ calls
for $1\le p\le\min\{d,\log(eR)\}$.

%% file: references.tex
\pdfbookmark[1]{AI usage}{aiusage}
\section*{AI usage}
The starting question is due to Attias, Hanneke and Ramaswami.
AI tools helped identify extensions.
Human guidance included asking whether an existing query lower bound
was optimal, requesting a separate investigation of every fixed mistake
multiple, and directing independent attempts at refutation and a
reorganization around this theorem. \mbox{OpenAI} Codex sessions
(GPT-6) carried out most of the mathematical development and writing.
The reported desktop model label during this work included
\texttt{gpt-6.3-astra}. A complete list of earlier identifiers is
unavailable. Prompts asked for matching constructions and algorithms,
tests at the half endpoint, a recursion for general multiples,
counterexamples, independent proof checks, simulated reviews and
revision into a self-contained paper. AI contributions included the
screening construction, the weighted potentials and merge optimization,
the sampling proofs, numerical certificates, literature checks, programs
and manuscript preparation. AI-assisted revisions included the
supporting-line proof, entropy exchange, single query cap,
prefix counterexample and counting reduction.

\pdfbookmark[1]{References}{biblist}

%% file: guide.tex
\pdfbookmark[1]{Guide to the appendices}{appendices-guide}
\section*{Guide to the appendices}\label{app:guide}
\lead{The common value}
Appendix~\ref{app:inverse} orients a maximizing tree.
Appendix~\ref{app:tree} hides its tasks. Appendix~\ref{app:merge}
reverses the splits and rules out better merges. Equations
\eqref{eq:envrec} and~\eqref{eq:topmass} bound the initial log potential.

\lead{The estimator for $A>1/2$}
Lemma~\ref{lem:split} makes the actual potential \eqref{eq:actual} pay for prediction.
Proposition~\ref{prop:est} requires two analyses of Appendix~\ref{app:algorithm}
without its budget check.
\begin{itemize}
\item \emph{Accuracy.} Lemma~\ref{lem:tail} bounds the omitted tail
in \eqref{eq:tail}. Appendix~\ref{app:conf} brackets the sampled sum
to prove \eqref{eq:floor} even with biased child estimates.
\item \emph{Cost.} Lemma~\ref{lem:price} prices prefixes in \eqref{eq:prefix} via the comparison potential.
In Appendix~\ref{app:bill}, sampling cancels the child's floor in \eqref{eq:charge},
giving \eqref{eq:bill} for truncated work.
\end{itemize}
The permutation rule in Appendix~\ref{app:entropy} underlies both
\eqref{eq:tail} and the root comparison \eqref{eq:rootgap}.
Only Appendix~\ref{app:couple} uses the latter. On the joint majority
event a copy with a raised root floor has the same cost.
Apply \eqref{eq:bill} to that copy unconditionally.

\lead{Other routes}
At $A=1/2$, Appendix~\ref{app:count} counts directly, bypassing
Proposition~\ref{prop:est}. Appendix~\ref{app:finish} converts either
estimate to mistakes and closes Theorem~\ref{th:fixed}.
For Theorem~\ref{th:vc} go directly to Appendices~\ref{sec:path}
and~\ref{app:smalllower}. The lower bound reuses
Appendices~\ref{app:join}--\ref{app:moment} and quantifies
Corollary~\ref{cor:ahr}. The fixed-depth proof of the qualitative claim
uses only Appendices~\ref{app:join}--\ref{app:transfer}.
Appendix~\ref{app:contrast} puts the embedding in context.
For the \hyperref[app:map]{diagram and example} see p.~\pageref{app:map}.

%% file: values.tex
\section{The value of a splitting tree}\label{app:value}

\subsection{Finite depth, inversion and orientation}\label{app:inverse}
At a node of dimensions $(x,y)$ allow a split into $(x-s,y)$ and
$(x,y-t)$ with $st\ge c$, $0<s\le x$, $0<t\le y$. The objective is
the sum of the leaf areas. Enlarging either dimension cannot hurt, so we
can impose $st=c$. Scaling one dimension by a factor and the other by
its reciprocal preserves the entire problem. In units of $c$, a node of
area $z=xy/c$ has children of areas
\[
                z-p,\qquad z-z/p,\qquad p=sy/c,\quad 1\le p\le z.
\]
Both decrease by at least one. The maximum is attained by compactness
at finite depth. Interchanging $p$ and $z/p$ exchanges the children.
At $z\le4$, their areas sum to at most $2z-2\sqrt z\le z$ whenever a
split exists. At $z>4$ a balanced split strictly beats stopping. Thus
the value is $V_c(x,y)=cW(xy/c)$ for \eqref{eq:bellman}. Take an optimum
that stops at every $z\le4$. A zero-area child would leave the other
with value at most $W(z-1)<W(z)$ by strict increase, proved below.
Thus all internal nodes have $z>4$ and can be oriented with
$1<p\le\sqrt z$, giving $s/x=p/z<1/2$ and $t/y=1/p<1$. We orient
the abstract tree before realizing it by a table.

For regularity, start with $W_0(z)=\max(0,z)$ on the real line and iterate
\[
 W_{j+1}(z)=\max\left\{W_0(z),\ \sup_{p\ge1}
        [W_j(z-p)+W_j((1-1/p)z)]\right\}.
\]
These functions are convex and nondecreasing as suprema of such
functions. At $z\ge0$, a choice $p>z$ contributes at most $W_j(z)$,
an attainable depth-$j$ bound. Thus $W_j$ gives the
depth-$j$ value, stabilizing on each bounded interval. In particular
$W$ is continuous, convex and strictly increasing on $[0,\infty)$,
since $W(z)=z$ up to 4. For $z>4$ any supporting line $az-b$ has
$a\ge3/2$ by the right derivative of the balanced lower bound at 4, and hence $b\ge4a-4\ge2$.
The same holds for the right support at 4. Evaluating this support at
$1/c_2$ and $1/c_1$ gives
\[
           f(c_1)-f(c_2)\ge c_2-c_1
                 \qquad(0<c_1<c_2\le1/4).
\]
For any fixed $j$, taking $j$ balanced levels gives $W(z)/z\ge
2^j(1-j/\sqrt z)$ for all sufficiently large $z$. This proves existence,
uniqueness and continuity of the inverse in Theorem~\ref{th:fixed},
including the convention at $1/2$. It is 1-Lipschitz. It is also convex,
since $f$ is a supremum of affine functions of $c$ by the supporting
lines for $W$, and the inverse on the strictly decreasing interval
preserves convexity.

\lead{Computability}
For rational $A>1/2$ choose an integer $j$ with $2^j>4A$ and set
$Z=(4j)^2$. The balanced construction gives $W(Z)>2AZ$.
On $[0,Z]$ the recursion is finite, with maxima over compact intervals
specified by polynomial inequalities. Thus even quantifier elimination
over the reals permits certified comparison to rational thresholds.
Alternatively, at a rational $z$, subdivide $[1,\sqrt z]$ into intervals
with rational endpoints, extending the last one up to a rational number
at most $z$. On $[a,b]$ bound the two child values from above at $z-a$
and $z-z/b$, and use the value of the split at $a$ from below. Recurse
with outward bounds. The depth is uniformly bounded and all arguments
stay in a fixed compact set, so continuity gives convergence as the
mesh and endpoint excess tend to zero. Enumerate in parallel rational brackets in $[4,Z]$ with reciprocal
width below the desired tolerance. Refine the bounds on both endpoint
values until one bracket certifies strict opposite signs of $W(z)-2Az$.
It exists by strict crossing. Its reciprocals enclose $c(A)$.
For $A=1/2$ use the definition. With an enclosure oracle for a real
$A\ge1/2$, first intersect a sufficiently short enclosure with
$[1/2,\infty)$ and use the 1-Lipschitz bound and rational endpoints.
This needs no equality test against $1/2$. The accuracy refers to
rational bounds before any decimal printing. It says nothing about
the running time of the learning algorithm.

\subsection{Where the one-split answer ends}\label{app:bend}
For $z\ge4$, write $J(z)=2z-2\sqrt z$. We show that $W=J$ on
$[4,z_*]$ and $W>J$ above $z_*$, with
\[
                    0.59979<1-1/\sqrt{z_*}<0.59980.
\]
Up to 5 both children have area at most 4. For $5\le z\le 11/2$ only
the first child can exceed 4 and its value there is $J(z-p)$. The gain
over $J(z)$ from splitting that child is
\[
 H(z,p)=z-2p-z/p-2\sqrt{z-p}+2\sqrt z,\qquad 1\le p\le z-4 .
\]
Here $H_p=-2+z/p^2+1/\sqrt{z-p}>0$, and at $z-4$ the gain is
$-(\sqrt z-p)^2/p<0$. For $11/2\le z\le13/2$ the same formula still
exhausts possible gains since $z-\sqrt z<4$ and $z-1\le11/2$.
Now $H_{pp}=-2z/p^3+1/(2(z-p)^{3/2})<0$ and $H_p(z,3/2)>0$.
For $3/2\le p\le z-4$ in this range,
\[
 H_z=1-1/p-\frac{p}{\sqrt z\sqrt{z-p}(\sqrt z+\sqrt{z-p})}>0.
\]
Indeed the subtracted fraction is at most $(5/2)/(2\cdot2\cdot4)$.
The maximum therefore increases strictly and continuously, crossing zero
once since $H(25/4,2)>0$. Beyond $13/2$ keep a maximizing $p$ from the
crossing. The displayed derivative stays positive and the two-level gain
is still available. To verify the numerical bracket, put
$z=(1-A)^{-2}$. At $A=0.59979$, the tangent in $p$ at $2.031562$ is
below $-10^{-4}$ at both ends $1,z-4$. At $A=0.59980$,
$H(z,2.031602)>3\cdot10^{-5}$. These rational tests follow by bounding
each $\sqrt u$ between $\lfloor\sqrt{10^{30}u}\rfloor/10^{15}$ and
this number plus $10^{-15}$.

\subsection{A small integer certificate at one mistake unit}\label{app:one}
Three balanced splits at $z=2797/250$ give successive child areas
greater than $7.8431532$, $5.0425901$ and $2.7970188$, respectively.
These are strict bounds by squaring and monotonicity of $z-\sqrt z$ above one. Eight such leaves beat $2z$.

For the reverse bound we give a certificate in 220 integer comparisons.
The following integers satisfy $10^4 W(X_i/16)\le U_i$.
\[
\begin{array}{c|rrrrrr}
 i&0&1&2&3&4&5\\\hline
 X_i&64&80&82&96&112&125\\
 U_i&40000&55279&57224&71011&90826&111100
\\ \midrule
 i&6&7&8&9&10&\\\hline
 X_i&127&136&152&168&179&\\
 U_i&114298&128930&158580&194609&223747&
\end{array}
\]
To check, use the line $a_0 X+b_0=625X$ up to 64, and for $j\ge1$
let $a_jX+b_j$ interpolate $(X_{j-1},U_{j-1}),(X_j,U_j)$.
All slopes are positive. The finite checks, for
$1\le i\le10$ and $0\le j\le k<i$, are
\begin{equation}\label{eq:int}
   \max\{0,(a_j+a_k)X_i+b_j+b_k-U_i\}^2
                       \le64X_i a_j a_k.
\end{equation}
One way to reproduce all 220 checks using just integers is to store
$(A_j,B_j,C_j)=(X_j-X_{j-1})(a_j,b_j,1)$ and $(625,0,1)$ at zero.
For each triple compute $P=A_j C_k$, $Q=A_k C_j$ and
$S=(P+Q)X_i+B_j C_k+B_k C_j-U_i C_j C_k$.
The counts with $S>0$ and $S^2>64X_i P Q$ are zero for every $i$.

Indeed, at $z=X_i/16$ both child arguments are at most $X_{i-1}/16$
because the grid gaps are at most 16. By induction and convexity,
interpolation bounds the scaled child values. If they use lines $j,k$,
their sum is at most
\[
   (a_j+a_k)X_i+b_j+b_k-16a_j p-a_k X_i/p
        \le (a_j+a_k)X_i+b_j+b_k-8\sqrt{X_i a_j a_k}.
\]
Thus \eqref{eq:int} proves the table. As $223747<223750$, the upper
endpoint has $W(179/16)<2\cdot179/16$, proving
$0.08938<250/2797<c(1)<16/179<0.08939$.

\subsection{Large fixed mistake multiples}\label{app:large}
In the separate limit $A\to\infty$, we have
$c(A)(\log A)^2\to4$. In fact $\log W(t^2)=(2+o(1))t$.
For the upper bound, let $p=at$ in \eqref{eq:bellman}. The square
roots of the two child areas are at most $t-a/2$ and $t-1/(2a)$.
For $0<a\le1$,
\[
                         2^{-a}+2^{-1/a}\le1 .
\]
With $a=e^{-u}$ the derivative of the left side in $u\ge0$ has the
sign of $(\ln2)\sinh u-u$, negative then positive, and the two endpoint
values are 1. Induction thus gives $W(t^2)\le C\,2^{2t}$, with $C$ covering
all stopping values. For the lower bound split equally until the square
root first falls below $\sqrt t$. Each step from $v\ge\sqrt t$ decreases
it by $1/(1+\sqrt{1-1/v})=1/2+o(1)$ uniformly. This gives at least
$(2-o(1))t$ levels and the final area exceeds one for large $t$.
Substitute $t=1/\sqrt{c(A)}$ and $W(t^2)=2At^2$.

%% file: hiding.tex
\section{Realizing the tree with a hidden table}\label{app:tree}

We give the lower bound without conditioning the online process on a
successful embedding. All probabilities in this appendix, until the last
transfer, include the random choice of the instance.

\subsection{A join and two simulation rules}\label{app:join}
We use the form of composition in \citet[Eq.~(20), Lemma~5.2]{wu},
changing the comparisons and embedding.
For each objective $w$ first subtract $\delta\sum_i 2^{-i}y_i$ from
$w\cdot y$, where $\delta$ is smaller than any positive score gap on the
entire cube (use 1 for a constant score). This realizes the public tie
rule on every subtable \citep[Lemma~5.1]{wu}. The score is now strict
on distinct words. Restricting to one block, fixing other bits, inserting
constant columns and flipping coordinates keep strict linear rankings
up to additive constants. The latter operations use injective embeddings.

Let $(G,u)$ and $(F,z)$ be independent left and right table--target
pairs. Put $C$ equal to a list of $M$ independent right words from a law
$\mu$, independent of both pairs. Join them as
\begin{equation}\label{eq:compose}
 \HH=(G\times C)\cup(\{u\}\times F),\qquad y^\star=u\Vert z .
\end{equation}
Repeated words have no effect on the oracle. Consider a policy with
cap $K$. Until and including the last left prediction, a reference run
answers from $G\times C$, including for preprocessing. It then answers
from $\HH$, keeping the history. All feedback is genuine. Public
parameters are held fixed even in auxiliary experiments. We use the
same policy with defaults on off-promise histories. Indeed at fixed
$T$ the input set is finite, so outside one null set of tapes the policy
terminates on every legal input. For each such tape we may take its
decision tree on legal inputs and complete other branches with default
predictions making no calls.

\begin{lemma}[First improvement]\label{size:exchange}
Suppose for each fixed strict linear right score the winner in $F$ has
density of $L^v(\mu)$ norm at most $D_0$, $v>1$. The probability of any
difference in replies is at most $D_0K(M+1)^{-1+1/v}$.
\end{lemma}
\begin{proof}
For the successive reference queries during the left part, let $A_j$
be the right words strictly beating the best comparison word. Then
\[
                         \EE\mu\big(\textstyle\bigcup_j A_j\big)
                             \le K/(M+1).
\]
To see this, add a fresh word and hold out a uniform index among the
$M+1$ draws. If it would ever improve on its deletion run, all queries
and replies agree up to that first improvement, with the query there
still the same. The held-out index must then win uniquely in the
augmented list. At most $K$ indices can do so in that single run.
This also treats duplicates.

At the first reply difference the queries are still identical. Since
$u\in G$, a strict right improvement by $F$ is necessary. At the first
\emph{right improvement}, which can precede the first reply difference,
the winning word lies in $A_j\setminus\bigcup_{i<j}A_i$ since the same word
was available earlier. Fix the tape, the left input and $C$. This fixes
the reference queries in question independently of $F$. Apply H\"older
to the disjoint differences to bound the conditional probability by
$D_0K^{1/v}\mu(\bigcup_j A_j)^{1-1/v}$. Jensen's inequality finishes
the proof.
\end{proof}

In the reference experiment the left learner samples $C$ and uses at most
one left call per query. It needs only the left labels revealed so far. For the right part we can generate the left
input, including all its true labels, and $C$ locally. Replay the left
reference history, then compare the two branches of \eqref{eq:compose}
using at most one right call per query. Thus lower bounds on designated
left and right predictions add. The transfer to the true run loses at
most the number of designated predictions times the discrepancy bound.
We never condition the simulated learners on transcript agreement.

\subsection{A common moment estimate}\label{app:moment}

We include the cube calculation to specify how much dilution is needed.
It follows the support averaging method of \citet[Lemma~3.1]{wu}.
Use uniform measure on a sign cube. Suppose that $S$ is a uniform
$k$-subset of $bk$ coordinates and, for each $S$, $f_S$ is a probability
density depending only on those $k$ bits. Let $v,w\ge2$ be even integers
with $b\ge(v-1)(w-1)$. Then
\begin{equation}\label{eq:momentmix}
               \norm{\EE_S f_S}_v^2
                  \le \EE_S\norm{f_S}_{w/(w-1)}^2.
\end{equation}
For completeness, let $T_\lambda$ multiply the Fourier coefficient of
the Walsh character $\prod_{i\in I}y_i$ by $\lambda^{|I|}$.
For $q=2j$, $\lambda=1/\sqrt{q-1}$, we have
$\norm{T_\lambda g}_q\le\norm g_2$. Indeed
$\tfrac12[(a+z)^{2j}+(a-z)^{2j}]\le(a^2+(2j-1)z^2)^j$,
since the successive ratios of $\binom{2j}{2i}/\binom ji$ are
$(2j-2i+1)/(2i-1)$. For $g=A+y_{\mathrm{last}}B$ apply this one-bit
bound and the triangle inequality in $L^j$ to get
\[
 \norm{T_\lambda g}_q^2\le
 \norm{(T_\lambda A)^2+(T_\lambda B)^2}_j
 \le \norm{T_\lambda A}_q^2+\norm{T_\lambda B}_q^2 .
\]
Induct and use orthogonality. Self-adjointness gives the dual contraction
from $L^{q/(q-1)}$ to $L^2$. For $f=\EE_S f_S$, applying the forward
bound to the inverse multiplier gives
\[
 \norm f_v^2\le\sum_I(v-1)^{|I|}\widehat f(I)^2
 \le\EE_S\sum_I ((v-1)/b)^{|I|}\widehat f_S(I)^2 .
\]
The second inequality uses Cauchy--Schwarz and the fact that a coefficient
can be nonzero only if $I\subseteq S$, of probability at most $b^{-|I|}$.
Apply the dual bound for $w$ to obtain \eqref{eq:momentmix}.

One may first embed this cube in a larger block on a uniform support
$O$, fixing all other bits at zero. Compare with the law $\mu$ of fair
bits on such a support and zeros elsewhere. If the bound holds for every
fixed $O$, it holds with the support retained in both laws. Forgetting
the support takes a conditional expectation of the density and does not
increase its norm.

\subsection{Lengths, rows and incoming flips}\label{app:screen}

Starting at $(1,1)$, apply \eqref{eq:split} at least once to form a fixed finite tree.
At every internal node $i$ require $s_i t_i=c$, $0<s_i<x_i/2$ and $0<t_i<y_i$.
Thus every leaf has both parameters positive. The oriented optimal
trees used in Appendix~\ref{app:finish} meet these requirements by
Appendix~\ref{app:inverse}. In particular
\begin{equation}\label{eq:pairroom}
       s_i+s_p<x_i\qquad
       \text{if $p$ is an internal node in the right subtree of $i$.}
\end{equation}
Fix $0\le\gamma<\kappa<\alpha<c$ and set
\[
 K=\lceil2^{\kappa D}\rceil,\qquad M=\lceil2^{\alpha D}\rceil,
 \qquad r_i=\lfloor s_i d\rfloor .
\]
The root starts with $d_{\mathrm{root}}=d$. A left turn at $i$ subtracts
$r_i$, a right turn subtracts nothing, so $d_i=x_i d+O(1)$. In this
appendix all implicit constants may depend on the fixed tree and rates.

At a leaf $i$ use the public threshold product from
\eqref{eq:benchmark} with $d_i$ chains, each having $2^{h_i}$ cuts and
$2^{h_i}-1$ columns, $h_i=\lfloor y_i L-C_{\mathrm{pad}}\rfloor$ for a fixed
constant $C_{\mathrm{pad}}$ chosen below. Use independent uniform cuts. The designated
comparisons are those on the true search paths. Their number over the
entire tree is deterministic,
\begin{equation}\label{eq:places}
        P=\sum_{i\ {\mathrm{leaf}}} d_i h_i
         =D\sum_{i\ {\mathrm{leaf}}}x_i y_i+O(d+L).
\end{equation}

The length of each node is determined bottom up. Each node receives
an external bit vector $e$ of its own length. This carries the most
recent enclosing flip, restricted to the node. The root receives zeros.
A leaf ignores $e$. At an internal node generate the left pair $(G,u)$
using the left portion of $e$. To produce the special right pair
$(F,z)$ from a right child of length $n$, proceed as follows, using
fresh independent randomness.
\begin{enumerate}
\item Set $b=v^2$ for an even integer $v$ fixed below, $w_0=4bn$,
and $N=\lceil w_0 R^{t_i}\rceil$. Draw a uniform $w_0$-subset $O$
of the $N$ right positions and inside it a uniform $4n$-subset $S$.
Use as real slots the first $n$ positions in $S$ where the right
portion of $e$ is zero. If there are too few, use the first $n$
positions in $S$ and record a failure.
\item Only now draw fresh fair bits $\xi$ on all of $O$. Pass to the
right child just the restriction of $\xi$ to the real slots in order.
Embed its columns there in order, fill the other positions with zero,
then XOR all rows and the target with $\xi$ on $O$.
\item Use \eqref{eq:compose}, drawing $M$ independent comparisons
from the law of fair bits on a fresh uniform $w_0$-subset of the $N$
positions, zero elsewhere. Each draw uses its own support.
\end{enumerate}
The parent length is the left length plus $N$. The number of indexed
rows before deduplication is deterministic, with recursion $M n_L+n_R$
for the two child counts. Its logarithm at every node is bounded by
$C_1D$, where $C_1$ can be fixed before $v$ and $C_{\mathrm{pad}}\ge0$. Indeed
leaves have at most $2^D$ rows and each level costs a factor at most
$M+1$. Fix $v$ sufficiently large that
\begin{equation}\label{eq:vchoice}
                    C_1/v+\kappa-\alpha(1-1/v)<0 .
\end{equation}
A right turn expands length by at most $(4b+1)R^{t_i}$. On any path
the sum of the right decrements plus the leaf height parameter $y_i$
is one. If $a_i$ counts right turns on the path to leaf $i$, choose
$C_{\mathrm{pad}}$ so that $\sum_{i\ {\mathrm{leaf}}} (4b+1)^{a_i}\le 2^{C_{\mathrm{pad}}}/4$.
The root then fits in $T/4$ positions. All leaf heights are positive for large $R$.

At any fixed node in the unconditioned construction the incoming vector
is either zero or i.i.d.\ fair. The last right turn selected the entire
set of slots before drawing the new flips, and subsequent left turns
only restrict to deterministic subblocks. Thus each screening failure
has probability at most $\PP\{\mathrm{Bin}(4n,1/2)<n\}=o(1)$ since every
$n$ tends to infinity. This bound averages over $e$. For $e=\mathbf 1$ failure is certain.

\subsection{The simulation for every fixed incoming vector}\label{app:simulate}

For every fixed $e$, each individual indexed row, and separately the
target, has a law independent of the value of $e$. Induct from the
leaves. For the ordinary branch use independence of the comparisons.
In the special branch fix $e,O,S$, hence the real slots. Conditional
on $\xi$, a specified indexed right child row has a law independent
of $\xi$ by induction, and the same is true of the child target.
Embedding and XOR therefore give a uniform word on $O$ for that index.
The left part is independent. This proof works even on screening
failures. The \emph{table} need not have the same law for different $e$.

Given $e,O,S$ and a fixed strict linear score, the winning right word
of the special branch has density $f_S$ relative to fair bits on $O$,
at most $2^{C_1D}$ by a union bound over the individual rows.
Marginals alone would not localize the density to $S$. The entire
child table uses only the passed flips and independent randomness.
Even on fallback, the common bits on $O\setminus S$ are independent
of all pool patterns and add a common score. Hence $f_S$ depends only
on the bits of $S$. Consequently \eqref{eq:momentmix} with $w=v$ and $\int f_S=1$ gives
\[
       \norm{\EE_S f_S}_v
       \le\left(\EE_S\norm{f_S}_{v/(v-1)}^2\right)^{1/2}
       \le 2^{C_1D/v}.
\]
The same bound holds after forgetting $O$. It is the pool $S$ that is uniform, not necessarily
the real slots. Lemma~\ref{size:exchange} and \eqref{eq:vchoice} give
$o(1)$ discrepancy uniformly over the incoming vector and the policy.

Inductively, for each fixed $e$, even a learner told $e$ with cap $K$
makes at least $(1/2-o(1))$ times the number of designated comparisons
in expected mistakes on those comparisons. The public leaf table is
independent of the cut. At a join, the left reference simulation
applies directly. For the right simulation fix the tape, the left
input, the comparisons, the two supports and the new flips. All this
determines the reference history through the left block. The right child
still uses its fresh random tape with just the specified incoming vector.
Flip back its labels when simulating predictions. Queries on fixed
filler positions before the first child prediction are preprocessing,
and queries after the last real slot can be omitted by the simulator.
Each special optimization needs at most one pulled-back call.
The induction applies to both children with the same cap, and the
discrepancy costs $o(1)$ times the number of designated positions at
this node. The tree is fixed. This proves the assertion without
conditioning on the screening events.

\subsection{Simultaneous exclusion of comparison rows}\label{app:vcproof}

At each internal node $i$, a specified $k$-set lies in a comparison
support with probability at most $R^{-t_i k}$. We use two union bounds.
\begin{enumerate}
\item $\vc(C_i)<r_i$ except with probability at most
$\binom{T}{r_i}M^{r_i}R^{-t_i r_i(r_i-1)}=o(1)$. Shattering requires
distinct witnesses for the $r_i$ single-zero patterns.
\item On every set of at most $d+1$ columns fewer than $J_i$ row
indices have at least $r_i$ ones. For a fixed integer $J_i$ with
$J_i(c-\alpha)>2$ the failure probability is at most
$F_{d+1}(T)\big(M\,2^{d+1}R^{-t_i r_i}\big)^{J_i}=o(1)$.
\end{enumerate}
Here $\log F_{d+1}(T)\le D+o(D)$ and $t_i r_i L=(c+o(1))D$.
With probability $1-o(1)$ both properties hold and screening succeeds
everywhere. Work on this event.

\lead{Descent invariant}
Challenge $d_{\mathrm{root}}+1$ positions. At node $p$ keep $d_p+1$
active positions $I_p$, identified with their root coordinates.
These sets are nested. Never shrink an earlier record $(I_i,C_i)$.
Every realized root pattern $a$ on the challenge satisfies
\[
  a|_{I_i}\in C_i|_{I_i}\ \text{for some recorded }i,
  \qquad\text{or}\qquad
  a|_{I_p}\oplus e_p\ \text{occurs on }I_p\text{ at }p ,
\]
where $e_p$ is the incoming mask restricted to $I_p$. Initially
there are no records and $e_p=0$.

\emph{Left.} If more than $d_p-r_p$ active positions lie on the left,
keep any $d_p-r_p+1$ of them. The left projection is the left table. Restrict $e_p$
accordingly, leaving dropped bits free.

\emph{Right.} If all active positions are real right slots, screening
gives $e_p=0$. Record $(I_p,C_p)$, covering the ordinary branch
with its bits unchanged. Descend the special branch on the same positions.
Only the new flip remains, precisely the child's incoming mask.
On a right--left--right path, the left turn restricts the first flip
to the whole left subblock. The next join takes the first $n$ positions
in its pool where this restriction vanishes, then flips only its special branch.

\emph{Stop.} Exclude the local alternative, translating the required
bits back by XOR with $e_p$. At a leaf two positions share a chain. Impose a missing pattern there. If neither descent applies at a join, oppose the special prefix at one
left position if present, or the fixed special bit on a filler otherwise.
At this join impose a missing comparison pattern on $r_p$ other right positions,
available since at most $d_p-r_p$ are on the left.

\lead{One completion for all records}
Reserve $\lfloor\delta d\rfloor$ free bits in $I_p$ for small fixed $\delta>0$.
The number $b_p$ of specified bits is at most $r_p+1$ at a join ($x_p>s_p$)
or two at a leaf ($x_p>0$), so there is room. Set all other free bits to
one, including those dropped earlier.

Each recorded $I_i$ has at least $d_i+1-b_p-\lfloor\delta d\rfloor$
prescribed ones. For small enough $\delta$ this is at least $r_i$
simultaneously, by \eqref{eq:pairroom} if $p$ is internal or by
$x_i>s_i$ if $p$ is a leaf.

Fewer than $J_i$ rows of each $C_i$ therefore still match. Each forbids
one string on the reserved positions since $I_p\subseteq I_i$. Eventually
$2^{\lfloor\delta d\rfloor}>\sum_i J_i$, so a completion violates
every alternative in the invariant and cannot be realized.

Conversely, the all-right leaf shatters one position per chain, $d_{\mathrm{root}}$
in all. The special branches preserve shattering under embedding and flips,
so the dimension is exactly $d_{\mathrm{root}}$ even after zero padding.

\subsection{Transfer to fixed inputs}\label{app:transfer}
Truncate just before call $K+1$ and continue with arbitrary predictions.
The unconditioned bound applies to this capped policy. Discarding bad
inputs loses at most $P\,o(1)$ since only the $P$ designated predictions
were counted. On each legal input with expected cost at most
$2^{\gamma D}$, removing the truncation loses at most $P\,2^{\gamma D}/K$.
Averaging and using \eqref{eq:places}, some fixed legal table and target
therefore force expected mistakes at least
\[
              \left(\tfrac12\sum_{i\ {\mathrm{leaf}}}x_i y_i-o(1)\right)D .
\]
The argument used no information about a learner's computation time.

\lead{Fixed depth suffices for Corollary~\ref{cor:ahr}}
For a fixed integer $k\ge2$, take a complete binary tree of depth $k$
with $s=t=1/(2k)$ at every split, so $c=1/(4k^2)$. At internal nodes
$x,y>1/2$, hence $s\le1/4<x/2$ and $t<y$. After $j$ left and $k-j$
right turns the leaf area is $xy=1/2+j(k-j)/(4k^2)\ge1/2$.
Thus the $2^k$ leaves force at least $(2^{k-2}-o(1))D$ expected
mistakes at budget $2^{cD/2}$ by taking $\gamma=c/2$ above.
For $q=o(D)$ the budget condition holds eventually for each fixed $k$.

\subsection{One public triple for all fixed multiples}\label{app:calibration}
Put $b_0=\lfloor L\rfloor-1$, $k=db_0$. Even restricting to the public
triple $(\vc(\HH),d_{\mathrm L},|\HH|)=(d,k,2^{k+1}-1)$ preserves \eqref{eq:fixed}.
Fix $0<\gamma<c<c(A)\le1/4$ and take an oriented optimum. Its root
must split since $1/c>4$ (Appendix~\ref{app:inverse}). Start with
$d_{\mathrm{root}}=d-1$, keeping $r_i$ unchanged. All strict margins persist.

Indexed counts satisfy $\log n_i\le x_i y_iD+o(D)$ by induction.
The two exponent bounds at a join, $(x_i-s_i)y_i+\alpha$ and $x_i(y_i-t_i)$,
are strictly below $x_i y_i$ since $s_i y_i>c>\alpha$ and $t_i>0$.
Thus $n=n_{\mathrm{root}}<2^k$ eventually as $k\ge D-2d$.
Given its sampled $w_0$-set, each independent comparison is uniform
on $2^{w_0}$ words. Thus repeats or collisions with special right rows
have probability at most $(M^2+Mn_R)2^{-w_0}=o(1)$ since a right-subtree
leaf of length $\Omega(dR^{y_j})$, $y_j>0$, ensures $w_0/D\to\infty$.

Append a flag and a public pool of $d$ threshold chains with $2^{b_0}$
cuts each, doubled on the first chain. Length is at most
$T/4+1+(d+1)2^{b_0}-d\le T$ eventually. Keep all $2^k$ products using
the shortest $2^{b_0}$ prefixes of ones on the first chain, plus the
first $2^k-1-n$ remaining products in lexicographic order. Public rows
alone have flag one. Zero the opposite block in each row and keep the
main target. Compare one main reply with the public optimum, breaking
ties lexicographically.

The public projection contains zero and shatters one column per chain
but no two from one chain. Adding zero on the main projection raises VC
dimension by at most one (delete any coordinate of a newly shattered set).
No pair across blocks or involving the flag is shattered. Without collisions
the count $2^{k+1}-1$ precludes depth $k+1$, while binary search on the
retained product gives a complete mistake tree of depth $k$.

Use the same padding, announcement and defaults even on bad draws.
Discard collisions only in Appendix~\ref{app:transfer}. Its lower bound
$(f(c)-o(1))D$ exceeds $AB$ eventually. Take the joint limit before
letting $\gamma\uparrow c(A)$. The upper bounds ignore disclosure.
Thus \eqref{eq:fixed} also holds over the full domain with the true triple
revealed on each input. The restriction above concerns one triple per $(T,d)$.

%% file: merging.tex
\section{Why arbitrary merges give the tree value}\label{app:merge}

Start at density one on length $x$. Rearranging and resetting any
part to one are free. A merge puts mass $M$ from length $r$ uniformly
on length $0<s\le r$, resets the released length to one and costs
$cM/s$. The return is $y$ times the final mass less all fees.

\begin{lemma}[Merge value]\label{lem:merge}
For $x,y,c>0$ the maximum over finite merge histories is $V_c(x,y)$.
\end{lemma}
\begin{proof}
To realize an optimal tree, first play on $(x,y-c/s)$, then merge the
whole output into length $s$ and reserve it. The fee implements the
reduction in rate exactly. Play on the released $(x-s,y)$ independently.
These are legal moves by Appendix~\ref{app:inverse}. At a leaf do nothing.

\lead{Price the history backwards}
Number the merges $1,\ldots,n-1$. At step $n$ collect all remaining
material. Write $M_j$ for the input mass at $j$, including the final
mass $M_n$. Output $i<n$ has length $s_i$ and density $\rho_i=M_i/s_i$.
Let $e_{ij}$ be the length from this output next used at $j>i$
without an intervening reset. Thus $\sum_{j>i}e_{ij}\le s_i$.
The remaining input at $j$ has unit density and length $a_j$.
Each portion in transit occupies space through its next use, so
\begin{equation}\label{eq:merge-space}
 M_j=a_j+\sum_{i<j}\rho_i e_{ij},\qquad
 a_h+\sum_{i<h\le j}e_{ij}\le x .
\end{equation}
Set $v_n=y$, $v_i=(\sum_{j>i}e_{ij}v_j-c)_+/s_i$ and
$B_i=\sum_{h\le i}v_h$. Multiply the two relations by $v_j$
and $v_h$, respectively, and sum. Since $s_iv_i\ge\sum_{j>i}e_{ij}v_j-c$,
\begin{equation}\label{eq:merge-bill}
 yM_n-c\sum_{i<n}\rho_i
 \le\sum_j a_jv_j\le xB_n-\sum_{i<j}e_{ij}(B_j-B_i).
\end{equation}
For each $i<n$ with $v_i>0$,
\[
 \sum_{j>i}e_{ij}(v_j-v_i)=c+v_i\bigl(s_i-\sum_{j>i}e_{ij}\bigr)\ge c .
\]
Drop zero prices and relabel. This cannot decrease $\sum_{j>i}e_{ij}(v_j-v_i)$ for any surviving $i$. We discard
only nonnegative charges in \eqref{eq:merge-bill}, with surviving $B_i$
unchanged. Every nonfinal price thus has a larger price to its right.
Put $\sigma_{ij}=(v_j-v_i)/(B_j-B_i)$. Each $i<n$ ties up space worth
at least $c/\max_{j>i}\sigma_{ij}$, so the return is at most
\begin{equation}\label{eq:merge-secants}
 U_x(v)=xB_n-c\sum_{i<n}\frac1{\max_{j>i}\sigma_{ij}}.
\end{equation}

\lead{One supporting line}
For every positive list ending at its strict maximum $y$, we prove
$U_x(v)\le V_c(x,y)$ by induction. A singleton gives $xy$.
Otherwise choose any $i<n$ minimizing $\sigma_{in}$.
All points $(B_j,v_j)$ lie on or below the line through $i,n$.
Thus $\max_{j>i}\sigma_{ij}=\sigma_{in}$ and for $k<i<j$,
$\sigma_{ki}\ge\sigma_{in}\ge\sigma_{ij}$. By averaging,
$\sigma_{kj}\le\sigma_{ki}$. Hence the prefix ends at its strict maximum
$v_i$, and cutting there preserves all earlier maximal slopes.
Suffix slopes are translation invariant. With $s=c/(y-v_i)$,
\[
 U_x(v)=U_x(v_1,\ldots,v_i)+U_{x-s}(v_{i+1},\ldots,v_n),
\]
since $c/\sigma_{in}=s(B_n-B_i)$. If $s\ge x$, the second term in
this algebraic identity is nonpositive. The first is at most
$V_c(x,v_i)\le V_c(x,y)$. Otherwise induction gives at most
$V_c(x,y-c/s)+V_c(x-s,y)\le V_c(x,y)$ by the split rule.
\end{proof}

%% file: potentials.tex
\section{Pricing prefixes of shattered sets}\label{app:pot}

This appendix constructs the potential and proves the deterministic
bounds needed to estimate it. Fix a rational $c>0$, an integer $m\ge2$
and rational $0<\eps<1/4$. Use
\[
 h=\lceil d/m\rceil,\quad d'=mh,\quad D'=d'L,\qquad E=d+\log(2T).
\]
All constants in $O_*(\cdot)$ may depend on $c,m,\eps$ and fixed
accuracy exponents. We take $d,R\to\infty$, so $D'/D\to1$ and
$E=o(D')$. In particular the term $O_*(d)$ will cover the cost, in
bits, of regrouping $O(d)$ coordinates into a fixed number of blocks.

\subsection{A finite list of weights}\label{app:dictionary}

Play the merge game with $m$ slots of length $1/m$ on the unit interval.
Start with densities all one. Select any $l$ slots and put their mass
uniformly into $k$ of them, $1\le k\le l$, resetting the rest to one.
For old densities with sum $S$ the new density is $S/k$ at each of
the $k$ slots, at cost $cS/k$. We allow $k=l$. Permutations and
resets to one are free. Every density is at least one.

Call a reachable list of $m$ densities a word. For a possible prefix
$\alpha$, let $b_\alpha$ be the least cost of any word beginning with
$\alpha$. This minimum exists, since each paid operation costs at least
$c$ and between paid operations only finitely many effects are possible.
Thus $b_\varnothing=0$, $b_{\alpha 1}=b_\alpha$ by resetting unused slots,
and $b_{\alpha w}\ge b_\alpha$. Complete words have permutation-invariant
cost. By Lemma~\ref{lem:merge}, replaying any cheapest construction
at half the price gives
\[
        m^{-1}\sum_i w_i-b_{w_1\cdots w_m}/2\le V_{c/2}(1,1)<U_0,
        \qquad U_0=2^{\lceil 2/c\rceil+2}.
\]
The last bound uses the depth bound in Appendix~\ref{app:inverse} and
leaf areas at most one.

Set $H_0=0$, $H_{t+1}=2(U_0+H_t+2)$. Retain a prefix if every initial
part of length $t$, including itself, costs at most $H_t$. Enumerating
at most $\lfloor H_m/c\rfloor$ paid operations suffices. In particular, if
$\alpha$ is retained and a completion $\alpha\tau$ satisfies
\begin{equation}\label{eq:ret}
              \frac1m\sum_{i=1}^{|\tau|}\tau_i
                        -(b_{\alpha\tau}-b_\alpha)\ge-1 ,
\end{equation}
then it too is retained. Indeed $b_{\alpha\tau}\le2(U_0+H_{|\alpha|}+1)$,
strictly below the next cutoff, and all intermediate prefix costs are
no larger. At the root this test preserves every permutation of the word.

For $l=m-|\alpha|$ remaining slots, the next letter $w$ has power and
incremental cost
\[
               \omega=\omega_l(w)=w+\eps l/m,\qquad
               b=b_{\alpha w}-b_\alpha .
\]
Write $\mathcal W_\alpha$ for the retained next letters, including one,
and $\mathcal W_\alpha^\downarrow$ for those preserving nonincreasing
order when $\alpha$ is nonincreasing. For every retained prefix define
\begin{equation}\label{eq:envelope}
 G_\alpha(y)=
 \max_{\alpha\tau\ {\mathrm{retained}},\,|\tau|=l}
   \left\{hLy\sum_{i=1}^l\omega_{l-i+1}(\tau_i)
             -D'(b_{\alpha\tau}-b_\alpha)\right\},\qquad y\ge0.
\end{equation}
The terminal function is zero. Otherwise $G_\alpha(0)=0$ and the function
is convex increasing with slopes at least $lhL$, so its inverse
$Y_\alpha$ is concave and $1/(lhL)$-Lipschitz. Thus
\begin{equation}\label{eq:envrec}
 G_\alpha(y)=\max_{w\in\mathcal W_\alpha}
     \{hL\omega y-D'b+G_{\alpha w}(y)\},\qquad
 G_\varnothing(1)\le D'\big(V_c(1,1)+\eps\big).
\end{equation}
The last inequality now uses the original merge price $c$. Removing the
power perturbations gives $G^0_\alpha$ with
$0\le G_\alpha(y)-G^0_\alpha(y)\le lhL\eps y$.

\subsection{The splitting property}\label{app:split}

Let $\KK\subseteq 2^{[T]}$ be a down-set (closed under taking subsets)
with known rank bound $lh$. Denote the number of its $j$-sets by $N_j$,
their total for $j<h$ by $N_{<h}$, and put
\[
 \KK_U=\{V:V\cap U=\varnothing,\ U\cup V\in\KK\}.
\]
In a sum over blocks $U$ we require $U\in\KK$. Both potentials below
are zero on the empty family. At $l=0$ they are one on the only
nonempty possibility $\{\varnothing\}$. For $l\ge1$ and a nonincreasing
prefix $\alpha$ the actual potential is
\begin{equation}\label{eq:actual}
 P_\alpha(\KK)=\sum_{w\in\mathcal W_\alpha^\downarrow}2^{-D'b}
 \left(N_{<h}+\sum_{|U|=h}P_{\alpha w}(\KK_U)^{1/\omega}\right)^\omega .
\end{equation}
The comparison potential $P_\alpha^*$ allows all of $\mathcal W_\alpha$
at every step, including in the recursion. On nonempty families
$1\le P_\alpha\le P_\alpha^*$ by the free letter one and the empty
short block. We use $z=\log P_\alpha$, $z^*=\log P_\alpha^*$ at the
state in question. Every individual branch satisfies
\begin{equation}\label{eq:branchsum}
             \sum_{|U|=h}2^{v_U/\omega}\le2^{(z^*+D'b)/\omega},
             \qquad v_U=\log P^*_{\alpha w}(\KK_U).
\end{equation}

\begin{lemma}\label{lem:split}
Let $\KK_0,\KK_1\subseteq\KK$ be down-sets, both avoiding position $i$.
Suppose $S\in\KK_0\cap\KK_1$ implies $S\cup\{i\}\in\KK$. Then
$P_\alpha(\KK_0)+P_\alpha(\KK_1)\le P_\alpha(\KK)$.
\end{lemma}
\begin{proof}
At $l=0$ both children cannot be nonempty since they would force a
singleton in the parent. For $l>0$ fix one letter and view the
powered sum as the $\ell_{1/\omega}$ functional of a nonnegative
vector. Short blocks have coordinate one and full blocks have coordinate
equal to the child potential. Pad by zeros on absent blocks. For a
full block occurring on either side the corresponding residual families
satisfy the hypotheses at the next level. Thus the parent coordinate
dominates the sum of the two child coordinates by induction. For a
duplicated short block $S$ move one copy to $S\cup\{i\}$. These extra
coordinates are distinct and unused by either child, and the parent
has value at least one there even if the new block is full.
For $0<p\le1$, $\|u+v\|_p\ge\|u\|_p+\|v\|_p$ on nonnegative vectors,
by normalizing each nonzero vector and using concavity of $x^p$.
Apply this with $p=1/\omega$ and sum over letters.
\end{proof}

\subsection{Three estimates from entropy}\label{app:entropy}

\begin{lemma}[Price and prefix bounds]\label{lem:price}
For nonempty down-sets and $l>0$,
\begin{align}
 z^*&\le G_\alpha(1)+O_*(E), \label{eq:topmass}\\
 z^*-z&\le O_*(E) \qquad(\alpha=\varnothing), \label{eq:rootgap}\\
 \log N_j-jL Y_\alpha(z^*)&\le(c+\eps)D'+O_*(d)
       \qquad (0<j\le lh,\ h\mid j,\ N_j>0). \label{eq:prefix}
\end{align}
The first and third bounds only require the comparison state.
\end{lemma}

\begin{proof}
\lead{Path representation}
Use $\log\sum_i 2^{a_i}=\max_\pi\{\Ent(\pi)+\sum_i\pi_i a_i\}$,
with base-two entropy $\Ent$ (equality at probabilities proportional
to $2^{a_i}$). In \eqref{eq:actual} a step selects a letter, then an
unordered block of size at most $h$. A short block terminates the path.
A full block continues on its residual family until no slots remain.
A path is legal exactly when its blocks are disjoint, their union belongs
to the down-set, and the letters and stopping convention are legal.
Repeated application of the identity gives the log potential as a
maximum over path laws. Collect the conditional entropy of each letter,
subtract $D'b$, and collect the conditional entropy of the block times
$\omega$, always given the preceding history. The power and reciprocal
power cancel on continuation values. For random letters, the block term
is averaged with its history-dependent multiplier.

We may fix the \emph{shape}, meaning the string of used letters and
the size of the last block, at a loss of $O_*(\log(2T))$. To see this,
pad stopped paths with dummy choices and condition a maximizing law
on the shape. By the chain rule the sum of unweighted entropy losses
is the entropy of the shape, at most $O_*(1)+\log(h+1)$. Each loss,
given the history, is a nonnegative mutual information. The multiplier
is known at that history and bounded by a design constant. Fees are
unchanged on average. Some fixed shape therefore gives the claimed
approximation. Conversely every law on legal blocks of a fixed shape
gives a lower bound on the log potential, namely
\[
              \sum_i\omega_i H_i-D'\sum_i b_i,\qquad
              H_i=\Ent(U_i\mid U_1,\dots,U_{i-1}).
\]
Each $H_i\le\log F_h(T)\le hL+O_*(d)$. Complete unused slots with
ones for free to obtain \eqref{eq:topmass}.

\lead{A permutation rule}
Fix a shape and any permutation $\pi$ of its blocks. There is a legal
law with the same block sizes in the original positions whose new
conditional entropies satisfy, simultaneously for every $j$,
\[
 \sum_{i\le j}H'_i
   \ \ge\ \Ent(U_{\pi(1)},\ldots,U_{\pi(j)})
   \ \ge\ \sum_{i\le j}H_{\pi(i)} .
\]
For the second inequality expose the indicated blocks in original
order with less conditioning. For the first, permute the blocks.
If a short block of size $k<h$ moves forward, fill it with a uniform
$(h-k)$-subset of the new last block, leaving $k$ elements there.
This preserves the union and hence legality.

Compare prefixes before and after this repair. A prefix containing
the filled block gains $\log\binom hk$ random bits given the full
original tuple, hence at least that many given the unrepaired prefix.
Conversely at most $\binom hk$ choices for the original short block
inside the filled one recover the unrepaired prefix, including the
donor block when present. The chain rule gives the first inequality.
Other prefixes are unchanged. Thus for any nonincreasing $a_i\ge0$,
summation by parts gives $\sum_i a_i H'_i\ge\sum_i a_i H_{\pi(i)}$.

\lead{Sorting at the root}
Complete a best fixed shape for $z^*$ by trailing ones.
Since $z^*\ge0$, the block entropy bound, $\eps<1/4$ and $E=o(D')$
give \eqref{eq:ret}. Every permutation survives at the same fee.
Sort the used letters and the $H_i$ separately in decreasing order.
The sorted entropies maximize the scalar product with both the sorted
letters and the decreasing positional bonuses. The new powers are
nonincreasing, so the permutation rule realizes at least this value.
This gives a law admissible for the actual root, proving
\eqref{eq:rootgap}. We do not sort across a fixed prefix.

\lead{Merging a suffix after an arbitrary prefix}
Let $j=kh$, $s=k/m$ and $r=\min\{1,\log N_j/(jL)\}$. We know
$\log N_j\le jL+O_*(d)$. If $r\le c/s$, \eqref{eq:prefix} follows.
Otherwise put $u=r-c/s$ and take a suffix attaining $G_\alpha^0(u)$.
If its $l$ densities sum to $S$, merge them into $k$ slots of density
$\bar w=S/k$ and reset the others. Keep the prefix fixed. This increases
the minimum word cost by at most $c\bar w$. For the resulting suffix
$\tau'$ with the $k$ new slots first,
\[
 khL r\bar w-D'(b_{\alpha\tau'}-b_\alpha)
      \ge hLu S-D'(b_{\alpha\tau}-b_\alpha)=G_\alpha^0(u)\ge0.
\]
Thus \eqref{eq:ret} retains the new word. It need not preserve decreasing
order across the prefix boundary. In the comparison potential choose a
uniform legal $j$-set and cut it deterministically into $k$ full blocks,
for example in increasing order. Terminate with an empty short block
if needed, at no additional cost. The full block entropies sum to
$\log N_j$, each weighted by at least $\bar w$. Hence
$z^*\ge G_\alpha^0(u)$. By the perturbation bound and minimum slope,
$Y_\alpha(z^*)\ge u-\eps$. Multiplying by $jL=sD'$ proves
\eqref{eq:prefix}.
\end{proof}

\subsection{Large contributions in the actual potential}\label{app:tail}

For any permitted actual step and $g\ge0$ let $y_w(g)$ be the unique
nonnegative solution of
\begin{equation}\label{eq:own}
          hL\omega y-D'b+G_{\alpha w}(y)=g .
\end{equation}
By \eqref{eq:envrec}, $y_w(g)\ge Y_\alpha(g)$. A branch need not attain
the maximum in the envelope, so equality is not assumed.

\begin{lemma}[First-block tail]\label{lem:tail}
Let $l>1$ and $g\ge z$. Write $X_U=P_{\alpha w}(\KK_U)$.
For any fixed $a>0$ there is a constant $C$ depending only on $a$
and the design such that
\begin{equation}\label{eq:tail}
 \sum_{\substack{|U|=h\\ \log X_U>G_{\alpha w}(y_w(g))+CE}}
               X_U^{1/\omega}
       \le T^{-a}2^{(g+D'b)/\omega}.
\end{equation}
\end{lemma}
\begin{proof}
If the inequality fails, choose the specified letter, choose the first
block from the displayed tail proportionally to $X_U^{1/\omega}$,
and use optimal actual continuation laws. The path objective exceeds
$g-O_*(\log(2T))$. Fixing a shape keeps the first block in the tail
and still gives a value within $O_*(E)$ of $z$, since $g\ge z$.

Keep the letters fixed and transpose blocks $1,j$ for any $j>1$
by the permutation rule in Appendix~\ref{app:entropy}. This is allowed
because the actual powers are nonincreasing. The new law need not stay
in the tail, but its value is at most $z$. Consequently
$(\omega_1-\omega_j)(H_j-H_1)\le O_*(E)$. The gap in powers is at
least $\eps/m$, so $H_j\le H_1+O_*(E)$.
With $q_1=H_1/(hL)$,
\[
             g\le hL\omega q_1-D'b+G_{\alpha w}(q_1)+O_*(E).
\]
The slope is at least $hL\omega$, so $H_1\ge hL y_w(g)-O_*(E)$.
But the full branch sum of the $X_U^{1/\omega}$ is at most
$2^{(g+D'b)/\omega}$. Therefore the log number of blocks in the tail
is at most $hL y_w(g)-CE/\omega$ by \eqref{eq:own}, also an upper
bound on $H_1$. Taking $C$ large yields a contradiction.
\end{proof}

%% file: estimate.tex
\section{Estimating the actual potential under a hard cap}\label{app:estimate}

The inputs are a membership test for $\KK$, the public rank bound $d$
and the design of Appendix~\ref{app:pot}. At depth $t$ the bound used is
$(m-t)h$, valid by padding at the root and subtracting $h$ at each
descent. A residual test appends the
already chosen blocks to its argument, rejecting overlaps. Thus it
costs at most one original membership test at any depth. All logarithms
of potentials in the analysis refer to nonempty families.

\newpage
\begin{proposition}[Root estimator]\label{prop:est}
For the fixed design, on every run the estimator uses at most
$2^{(c+\eps+1/m)D'+o(D')}$ membership tests. It returns an exact
nonemptiness bit and a numerical estimate. For a nonempty input the
root estimate has relative error at most $4T^{-4}$ except with
probability at most $T^{-3}$, for all sufficiently large $d,R$.
\end{proposition}

The algorithm has a single budget for the entire root estimate. We
first analyze accuracy with \emph{no} budget checks. We separately
bound the expected cost truncated at the budget. Only at the root
do we combine the bounds.

\subsection{Algorithm}\label{app:algorithm}
Let $\Gamma$ be the ceiling of the largest power and $F$ the maximum
number of next letters in the retained tree. Set
\begin{align*}
 E_0&=d+\lceil\log(2T)\rceil,\quad D_0=d'\lceil L\rceil,\quad
 \sigma=\lceil(E_0^2D_0)^{1/3}\rceil,\quad
 \tau=\lceil(E_0D_0^2)^{1/3}\rceil,\\
 g_0&=m\left\lceil\log F+\Gamma\log F_h(T)\right\rceil,\quad
 J=T^{20m+40},\quad \mathfrak C=(c+\eps)D',\\
 H&=2^{\lceil hL+\mathfrak C+\tau\rceil}.
\end{align*}
Here $F_h(T)=\sum_{i=0}^h\binom Ti$. We have
$E=o(\sigma)$, $\sigma=o(\tau)$ and $\tau=o(D')$. The trivial bound
in \eqref{eq:actual} with every child replaced by the largest possible
comparison value gives $z^*\le g_0$ by induction over the levels.

\lead{Root and budget}
Call $\mathrm{Eval}(\varnothing,\KK,0)$. Count all membership tests,
including the first empty-set test. Before test $H+1$ abort the whole run
and return the stored root bit with numerical zero. There are no trial or
child budgets. The \emph{full run} omits this single budget check.

\lead{Call $\mathrm{Eval}(\alpha,\KK,p_0)$}
The output is a nonemptiness bit and an estimate. Put $l=m-|\alpha|$.

\emph{1. Test.} Store the bit $\one\{\varnothing\in\KK\}$.
If zero, return $(0,0)$. If one and $l=0$, return $(1,1)$.
For $l>0$ even $\{\varnothing\}$ uses \eqref{eq:actual}.

\emph{2. Guess.} For integers $g$ descending from $\max(g_0,p_0)$ to
$p_0$, let $M_g$ be the median of $2T^2+1$ independent trials below.
Return $(1,M_g)$ as soon as $M_g\ge 2^g/3$ or $g=p_0$.
A numerical zero never changes the stored bit.

\lead{Trial at guess $g$ with $l>0$}

\begin{enumerate}
\item Test all sets of size at most $h$ to list those in $\KK$.
For $l=1$, return $\min(2^g,P_\alpha)$ computed by \eqref{eq:actual},
since every legal full block has child value one.
\item For each $w\in\mathcal W_\alpha^\downarrow$ use its $b,\omega$
and compute
\[
 Z_w=2^{(g+D'b)/\omega},\qquad
 p_w=\left\lceil G_{\alpha w}(y_w(g))+\sigma\right\rceil .
\]
Initialize $\widehat A_w=N_{<h}+N_h$. For every listed $h$-set $U$
and $1\le p\le p_w$, independently select $(w,U,p)$ with probability
\begin{equation}\label{eq:thin}
       \pi_{wp}=2^{\min(0,\lceil\log J+(p-g-D'b)/\omega\rceil)} .
\end{equation}
For each selected triple call $\mathrm{Eval}(\alpha w,\KK_U,p)$
with fresh randomness and take its numerical output $\widehat X$.
The child is nonempty since $U\in\KK$. Use the rounded probability \eqref{eq:thin}
in the update $\widehat A_w\gets\widehat A_w+d_p(\widehat X)/\pi_{wp}$,
where
\[
         d_p(x)=\min(x,2^p)^{1/\omega}
                         -\min(x,2^{p-1})^{1/\omega}.
\]
\item Return
$\displaystyle 2^g\min\left\{1,\sum_w\min(1,\widehat A_w/Z_w)^\omega\right\}$.
\end{enumerate}
Indeed each $X_U=P_{\alpha w}(\KK_U)$ is at least one, so
$X_U^{1/\omega}=1+\sum_{p\ge1}d_p(X_U)$. The level-zero ones are already
in $N_h$. Equation~\eqref{eq:own} gives
$p_w\le g+D'b+\sigma+1$, hence every floor and guess is $O_*(D'+E)$
by fixed depth. The $g$ in this algorithm is a log scale, and the
algorithm never tests whether it is above the truth.

\lead{Finite implementation}
The designs are rational. Solving \eqref{eq:own} for $hLy_w(g)$ takes
the minimum of finitely many affine expressions in $L$ with rational
coefficients. The equation then supplies $G_{\alpha w}(y_w(g))$.
Comparisons of rational combinations of logarithms of positive
rationals reduce to integer powers after clearing denominators.
All powers in the estimator are rational powers of nonnegative
algebraic numbers, and the sampling probabilities are dyadic.
Thus no extra comparison oracle or infinite-precision random draw is
needed. Local computation can be very large.

\subsection{Accuracy of the full run}\label{app:conf}

Call a guess \emph{safe} if $g\ge z$, and put $\eta_t=T^{-4(t+1)}$ at
depth $t=m-l$. We claim that, except with probability $T^{-4}$, all
returned estimates in the full run satisfy
\begin{equation}\label{eq:floor}
           |\widehat P-P_\alpha|\le4\eta_t\max(P_\alpha,2^{p_0}),
\end{equation}
and every median at a safe guess in such a call differs from
$P_\alpha$ by at most $\eta_t 2^g$. This is two-sided at every node.
These bounds require no comparison between $z$ and $z^*$.

\lead{Two deterministic bounds for an increment}
Fix the input and a safe guess in a trial with $l>1$.
For a given letter $w$ abbreviate $X_U=P_{\alpha w}(\KK_U)$.
Suppose a child estimate with floor $p$ satisfies \eqref{eq:floor},
so its error is at most $\delta\max(X_U,2^p)$ for
$\delta=4\eta_{t+1}\le1/8$. Then
\[
 d_p((1-4\delta)X_U)\le d_p(\widehat X)\le d_p((1+4\delta)X_U).
\]
Indeed for $X_U\ge 2^{p-2}$ use monotonicity. Otherwise all three
increments vanish, since even $\widehat X\le(1/4+\delta)2^p$.
The bounding increments depend only on the truth.

\lead{A test on local coins}
Use the same inclusion indicators $I_{Up}$ for the two sums
\[
 A_w^\pm=N_{<h}+N_h+
      \sum_U\sum_{p=1}^{p_w}\frac{I_{Up}}{\pi_{wp}}\,
              d_p((1\pm4\delta)X_U),
 \qquad A_w=N_{<h}+\sum_U X_U^{1/\omega}\le Z_w ,
\]
where $U$ ranges over legal full blocks. The last inequality follows
from \eqref{eq:actual} and safety. Analyze these sums \emph{without}
assuming any child is correct. For $a\ge0$ we have
\[
      1+\sum_{p=1}^{p_w}d_p(a)
                =\min(2^{p_w},\max(1,a))^{1/\omega}.
\]
Thus perturbing $X_U$ changes the contribution with cutoff by at
most $4\delta X_U^{1/\omega}$, since $X_U\ge1$ and $1/\omega\le1$.
For the cutoff itself use Lemma~\ref{lem:tail} with exponent $4m+2$
and $\sigma/E\to\infty$. It follows that
\[
 |\EE A_w^\pm-A_w|
   \le 4\delta A_w+\sum_{\log X_U>p_w}X_U^{1/\omega}
   \le (4\delta+T^{-4m-2})Z_w=o(\eta_t)Z_w .
\]
A term with $\pi_{wp}<1$ is at most $Z_w/J$ after reweighting.
Each sum has independent terms and mean at most $2Z_w$, hence
variance at most $2Z_w^2/J$. By Chebyshev and fixed $F,\Gamma$,
with probability $1-o(1)$ both sums for every letter are within
$\eta_t Z_w/(F\Gamma)$ of $A_w$. Call this trial good.
The two sums need not be independent.

\lead{Simultaneous majorities}
Preassign independent tapes even for calls and guesses never reached.
A call address specifies at each descent a guess, repetition, letter,
block and bin. There are at most $2^T$ blocks, all other choices have
polynomially many possibilities for the fixed design, and depth is at
most $m$. Thus there are at most $2^{O_*(T)}$ candidate medians.
At each safe one goodness depends only on the local inclusion coins,
which are fresh across repetitions. A majority of the $2T^2+1$ trials
is good except with probability $\exp(-\Omega(T^2))$. A union bound
costs less than $T^{-4}$. With $l=1$ the safe trials are exact.

\lead{Deterministic induction}
On this joint event work from the leaves up. If all children obey
\eqref{eq:floor}, a good trial has $\widehat A_w$ between $A_w^-$ and
$A_w^+$. On $x\ge0$, the function $\min(1,x)^\omega$ is
$\Gamma$-Lipschitz and $\sum_w(A_w/Z_w)^\omega=P_\alpha/2^g\le1$.
Thus the trial, and hence the median, has error at most $\eta_t2^g$.
The first guess is safe. Continuing at a safe guess requires
$P_\alpha<2^{g-1}$, keeping the next one safe. An early return requires
$P_\alpha>2^{g-2}$, and a return at the floor already has the scale
$2^{p_0}$. This proves \eqref{eq:floor}.

\subsection{Truncated cost at every guess}\label{app:bill}

Without conditioning on accuracy, charge full-run work $Q'$ at
$\mathcal R(Q')=\EE\min(1,Q'/H)$.
This charge is at most one and subadditive even with dependence.
Clipping imposes no budget on a child. We do not bound $\EE Q'$ this way.
Write $a\lesssim b$ for $a\le2^{O_*(\sigma)}b$, absorbing polynomial
factors through the fixed depth. We can clip any summand of an upper
bound even with such factors, since for $A\ge1$ and $x,y\ge0$,
$\min(1,A(x+y))\le A(\min(1,x)+y)$. Also
$\min(1,t)\le t^{1/a}$ for $t\ge0$, $a\ge1$.

For a nonempty state with $l>0$, let $\bar\omega$ be its incoming
power, using $\Gamma$ at the root. Each outgoing power $\omega$ of
the actual potential satisfies $1\le\omega\le\bar\omega$. Put
\[
 \mathcal N_\alpha(g)=
  \sum_{u=0,h,\ldots,lh} N_u(\KK)\,2^{-uLY_\alpha(g)-\mathfrak C-\tau}.
\]
By \eqref{eq:prefix} this is at most $2^{-\tau+O_*(d)}$ at $g=z^*$.
Each exponent varies by at most the change in $g$, since $Y_\alpha$
is $1/(lhL)$-Lipschitz. Thus for any real $g\ge0$,
$\mathcal N_\alpha(g)\le2^{(z^*-g)_+-\tau+O_*(d)}$.

We claim that for one trial at guess $g$ and an entire call with floor
$g$, safe or otherwise, in the algorithm's range,
\begin{equation}\label{eq:bill}
 \mathcal R(Q')\lesssim
            \mathcal N_\alpha(g)+2^{(z^*-\tau-g)/\bar\omega}.
\end{equation}
The sum tracks local enumeration ($u=0$) and unions of blocks ($u>0$).
The second term covers large comparison values. The margin $\tau$ above
$hL+\mathfrak C$ in $\log H$ makes both small at the raised root floor.

Prove the trial bound from the child call bounds, then sum over all
repetitions and higher guesses on preassigned tapes. Both terms decrease
weakly in $g$ and there are polynomially many trials per call.
Local enumeration and the initial test cost at most $2^{hL+O_*(d)}$,
covered after division by $H$ by the $u=0$ term. This handles $l=1$.

\lead{The sampling factor cancels the child's floor}
For $l>1$ fix $w,U$ and let $\beta=\alpha w$, $v=v_U=\log P^*_\beta(\KK_U)$.
Write $\mathcal N_\beta$ for the child's sum on $\KK_U$.
For $1\le p\le p_w$ let $Q'_p$ be the full child cost at floor $p$.
We show
\begin{equation}\label{eq:charge}
 2^{p/\omega}\mathcal R(Q'_p)\lesssim
  2^{(v-\tau)/\omega}+2^{p_w/\omega}\mathcal N_\beta(p_w).
\end{equation}
Indeed the child's incoming power is exactly $\omega$. Multiplying its
second term in \eqref{eq:bill} by $2^{p/\omega}$ gives the first term
of \eqref{eq:charge}.

For $p\le v$, before multiplication, clip the child's first sum at one.
Up to the stated factors this gives
\[
  \min(1,\mathcal N_\beta(p))\lesssim
     \min(1,2^{v-\tau-p})\le2^{(v-\tau-p)/\omega}.
\]
For $v<p\le p_w$, the remaining exponents $p/\omega-uL Y_\beta(p)$
are convex in $p$. Bound each summand by the sum of its endpoint
values on $[v,p_w]$. At $v$, $2^{v/\omega}\mathcal N_\beta(v)
\lesssim 2^{v/\omega-\tau}\le2^{(v-\tau)/\omega}$. This evaluates
only a real function, even if $v$ is nonintegral. The other endpoint
gives the remaining term of \eqref{eq:charge}.

\lead{Summing the charges}
A fresh child tape lets us multiply the expected charge by
$\pi_{wp}\le 2J\,2^{p/\omega}/Z_w$. After \eqref{eq:charge} we need
only divide by $Z_w$ and sum over $U,w$ and polynomially many bins.
By \eqref{eq:branchsum},
\[
     \sum_U 2^{(v_U-\tau)/\omega}/Z_w
         \le 2^{(z^*-\tau-g)/\omega}.
\]
Clip this contribution at one \emph{before} changing powers.
For $z^*-\tau-g\ge0$ one is already enough. Otherwise
$\omega\le\bar\omega$ permits increasing the denominator to
$\bar\omega$. This gives the second term of \eqref{eq:bill}, since
the number of letters is fixed.

For the other contribution put $y=y_w(g)$. By \eqref{eq:own},
$2^{p_w/\omega}/Z_w\lesssim2^{-hLy}$ and
$Y_\beta(p_w)\ge y\ge Y_\alpha(g)$. Thus
\[
 \sum_U \frac{2^{p_w/\omega}}{Z_w}\mathcal N_\beta(p_w)
  \lesssim\sum_{u=0,h,\ldots,(l-1)h}
  \binom{h+u}h N_{h+u}(\KK)2^{-(h+u)Ly-\mathfrak C-\tau}
  \lesssim\mathcal N_\alpha(g).
\]
Every split is legal by downward closure and $\binom{h+u}h\le2^{mh}$.
This proves \eqref{eq:bill}.

\subsection{Combining the bounds only at the root}\label{app:couple}

On a nonempty input raise only the root floor to $a=\lceil z\rceil$
in an analysis copy of the full run. Both runs begin at $g_0\ge a$
and share tapes at common guesses. On the joint majority event of
Appendix~\ref{app:conf} the original run stops by $a$ since $P_\varnothing>2^{a-1}$.
The costs and outputs then coincide. The algorithm never needs $a$.

Apply \eqref{eq:bill} \emph{unconditionally} to the copy's cost $Q'_a$.
By \eqref{eq:rootgap}, $z^*-a\le O_*(E)$ at the root. Thus
\[
 \PP(Q'_a\ge H)\le\mathcal R(Q'_a)
 \lesssim 2^{-\tau+O_*(E)}+2^{(-\tau+O_*(E))/\Gamma}.
\]
This is below $T^{-4}$ for large $d,R$ since $\Gamma$ is fixed,
$\log T\le E=o(\sigma)$ and $\sigma=o(\tau)$. Off the two bad events
the budgeted run returns the full answer, with relative error at most
$4T^{-4}$ by \eqref{eq:floor}. The failure probability is at most
$2T^{-4}\le T^{-3}$, proving Proposition~\ref{prop:est}.

%% file: endpoint.tex
\section{Counting at the half endpoint}\label{app:count}

For $A=1/2$ we use the total number of shattered sets. This appendix
proves the following membership-test guarantee. The fixed design parameter
$m\ge2$ is arbitrary, and $h=\lceil d/m\rceil$.

\begin{proposition}\label{prop:count}
For a down-set on $[T]$ with given rank bound $d$, one can return an
exact nonemptiness bit and a size estimate with at most
$2^{D/4+hL+o(D)}$ membership tests on every run. On a nonempty input,
relative error is at most $T^{-4}$ except with probability at most
$2^{-2T}$ for all sufficiently large $d,R$.
\end{proposition}

\subsection{An order for almost every set}
Write $n=|\mathcal D|$ for a down-set with known rank bound $t\le d$,
and $n_U$ for the number of its members containing $U$.
This is the size of the residual down-set, of rank at most $t-|U|$,
tested by rejecting overlaps and otherwise appending $U$ for one test.
Let $H\ge n\ge1$, $0<\rho<1$, and $C=2^{3d+1}/\rho$. At each size
$1\le k\le t$, all but at most $\rho H$ members admit an order such
that each prefix $U$ of size $j$ satisfies
\begin{equation}\label{eq:rare}
                         n_U\le C H^{1-j/k}.
\end{equation}
Indeed, suppose $b>\rho H$ members have no such order. Start with
these $b$ sets. If the number $b'_U$ of survivors containing some $U$
satisfies $0<b'_U<b n_U/(2^{d+1}n)$, remove all these survivors.
Repeat until impossible. Each $U$ can trigger only once and
$\sum_U n_U\le 2^dn$, so at least half the sets remain.

Freeze the survivors and grow a prefix with $b'_U>0$.
For $\ell=k-j>0$, the number $p$ of possible next elements satisfies
$b'_U\le\binom p\ell\le(ep/\ell)^\ell$. The rarest such element $i$
has $b'_{U\cup\{i\}}\le\ell b'_U/p\le e(b'_U)^{1-1/\ell}$.
Iterating, $b'_U\le e^k b^{1-j/k}$. The stopping rule implies
$n_U\le(2^{d+1}n/b)b'_U\le CH^{1-j/k}$. This orders a supposed
exception.

\subsection{The algorithm}
Every call stores the test of $\varnothing\in\mathcal D$ separately
from its estimate, which can be zero on failure. Return numerical
zero if empty and one if nonempty with \emph{supplied bound} $t=0$.
For $t>0$ proceed even at actual rank zero, when each untruncated
trial counts just the empty set. Put
\[
 \eta=T^{-4},\quad a=\eta/8,\quad \rho=a/(4d),\quad
 V_0=2+8dC,\qquad N=\lceil800d V_0/a^2\rceil .
\]
Here $H$ denotes a size guess, local to this appendix. Use
$H=2^T,2^{T-1},\ldots,1$. At each, take the
median of $2T^2+1$ independent trials. Stop with that median if it is
at least $H/3$ or $H=1$.

The $N$ repetitions in each trial draw independent groups of raw trees,
one tree per size $1\le k\le t$. All groups share a fresh dictionary
independent of the trees. A history is an ordered partition of a $k$-set
into unordered blocks of size $h$ (last possibly shorter).

For fixed $k$, assigning block indices gives at most $J=m^d$ histories
per endpoint or prefix set.
Start at the empty history, and let
\[
                        q_j=2^{-\lceil (j/k)\log H\rceil}.
\]
From a reached history of size $j$, try each disjoint block of size
$j'-j$. Flip an independent $q_{j'}/q_j$ coin. On heads, test the union
and extend if legal. In the raw tree before the trial cap, each fixed
history ending at a member has probability $q_k=1/H$ by downward closure.
Paths use separate coins after diverging, even at equal unions.

\lead{Which hits count}
For each legal nonempty proper block prefix, key the dictionary by its
union $U$. Give $U$ an entry
$\widehat n_U$ from the numerical output of a recursive call with
bound $t-|U|$ and its own independent tape. The residual is nonempty. For each endpoint designate
the first history in a public ordering of \emph{all} its histories
satisfying $\widehat n_U\le 2CH^{1-j/k}$ at every such prefix.
There may be none. This uses the assignment idea of
\citet[Definitions~4.2--4.3]{ers}. Choosing the first surviving history
instead would, for two admissible histories diverging at the root,
give probability $1-(1-1/H)^2$ in place of $1/H$.
After any complete hit, look up all relevant subsets of its endpoint,
at most $2^d$ entries, generating missing ones on demand. The dictionary
does not prune the sampling trees. Return one for the empty set plus
$H/N$ per hit of a designated history over all repetitions and sizes.

\lead{Per-trial budgets}
This separate algorithm caps trials individually. Let $l=\lceil t/h\rceil$
and use $\sigma$ from Appendix~\ref{app:algorithm}. Allow each trial
$2^{\lceil D/4+hL+l\sigma\rceil}$ membership tests, including all
descendant tests. Before exceeding any caps, abort the outermost
affected trial, discard unfinished descendants and record zero in
its median. Count each initial test in all enclosing trials and the
root's initial test separately.

\subsection{Verification}
Induct on $l$, with the initial empty-family and zero-bound calls exact.
Call $H\ge n$ safe. At such a guess lift only the current trial cap,
retaining all descendant caps.
In the $N$ repetitions, the expected number of raw complete hits is
at most $NJ n/H\le NJ$. The list of all requested dictionary entries
depends only on the trees. Any child invocation decreases $l$ by at
least one, as a nonempty proper block prefix has size at least $h$.
Thus the probability of requesting any inaccurate entry is at most
$NJ2^d 2^{-2T}=o(1)$ by independence and $d+\log(2T)=o(T)$.

For analysis imagine the dictionary filled in advance, independently
of the repetitions. Correct all inaccurate entries to their true values. Fix the corrected dictionary without conditioning on successful
lookups. The trees retain their independent laws. Whenever the uncorrected
trial requested only accurate entries, its output agrees with this
modified trial. At most $\rho H$
members per size have no representative by \eqref{eq:rare}. On a
designated history $n_U\le4CH^{1-j/k}$ at each nonempty proper block
prefix. If $m_k$ sets have representatives and $X_k$ counts their hits
in one repetition, then
\[
                \EE X_k=m_k/H,\qquad \EE X_k^2\le V_0 m_k/H.
\]
The diagonal and pairs diverging at the root contribute at most
$2m_k/H$. For a nonempty longest common prefix of size $j$ there
are at most $4Cm_kH^{1-j/k}$ ordered pairs. Their joint probability
is $H^{-2}/q_j\le2H^{-2+j/k}$, proving the bound by summing over $j$.
Thus $\EE(\sum_k X_k)^2\le dV_0 n/H$ by Cauchy--Schwarz.
Chebyshev bounds deviations of the trial estimate from its conditional
mean by $aH/2$ except with probability at most $4d V_0/(Na^2)\le1/200$.
The missing mass costs at most $d\rho H=aH/4$.

For a transition from $j$ to $j'$ at size $k$, expected direct tests
per repetition, including failed membership tests, are at most
\begin{align*}
 J\binom T{j'-j}\min\{n,\tbinom Tj\}H^{-j'/k}
 &\le J\binom T{j'-j}\binom Tj^{1-j'/k}\\
 &\le 2^{j'(1-j/k)L+O_m(d)}
 \le 2^{D/4+hL+O_m(d)} .
\end{align*}
Indeed $\binom Ti\le e^d R^i$ for $i\le d$ and
$j'(1-j/k)\le k/4+h$. Summing the direct costs and charging the
expected $NJ2^d$ lookups at their full child caps, including their
guesses and repetitions, gives expected cost at most
$2^{D/4+hL+(l-1)\sigma+O_m(E)}$. Since $E=o(\sigma)$, the probability of reaching the current cap is
$o(1)$ by Markov. This covers every timeout at this level. Even if
several caps bind together, lifting this cap leaves all tests up to
the cap unchanged, although a descendant may cancel the next test.

Each safe trial therefore has error at most $aH$ with probability at
least $7/8$ for large $d,R$. The median failure probability is
$\exp(-\Omega(T^2))$. Union over all $T+1$ guesses, preassigning fresh
tapes, gives failure probability at most $2^{-2T}$. On success, continuing
requires $n<H/2$ and stopping gives $n>H/4$, proving relative error
at most $4a$. The first guess is safe so no unsafe guess is needed.
This closes the induction. Since $l\le m$, the full cap has the claimed
exponent. All sampling coins here are dyadic.

\subsection{A matching obstruction for membership tests}\label{app:countlower}

Even estimating the size within any fixed factor $K>1$ with probability
at least $2/3$ on each input needs $2^{D/4-O(d)}$ worst-case expected
membership tests in the joint limit. This holds with \emph{exact} rank
$d$ given. For $R\ge25$, $r=\lfloor d/2\rfloor$ and a uniform $b$-set $U\subseteq[T]$,
$b=\lceil 4d\sqrt R\rceil$, compare
\[
 \mathcal D_0=\{S\subseteq[T]: |S|\le r\}\cup 2^{[d]},\qquad
 \mathcal D_U=\mathcal D_0\cup\{S\subseteq U: |S|\le d\}.
\]
The public cube fixes the rank of both families. We have
$|\mathcal D_0|\le 2(2eR)^{d/2}$ by the binomial bound and
$|\mathcal D_U|\ge\binom bd\ge(4\sqrt R)^d$.
Their factor-$K$ intervals are disjoint for large $d$.

Run the algorithm with the same tape on both inputs. A first discrepancy
requires a set of size at least $r+1$ on the $\mathcal D_0$ run to lie
inside $U$. Conditional on that run, each test does this with probability
at most $(b/T)^{r+1}$. Yet for every $U$ the outputs differ with probability
at least $1/3$. A union bound and averaging thus give
\[
       \EE_{\mathcal D_0} Q_{\mathrm{run}}
                \ge \tfrac13(T/b)^{r+1}\ge 2^{D/4-O(d)} .
\]
Proposition~\ref{prop:count} for arbitrarily large fixed $m$ matches
the exponent $1/4$. Section~\ref{sec:algorithm} transfers it to counting
shattered sets by feasibility since $2^d=2^{o(D)}$. This argument
covers neither fixed rank nor linear optimization.

%% file: closing.tex
\section{From potential estimates to the exact targets}\label{app:finish}

Let $V$ be the nonempty set of rows extending the actual feedback, and
$V_0,V_1$ the two proposed restrictions. A version's shattered sets form
a down-set of rank at most $d$, denoted by $\mathcal S(V)$, with
$\mathcal S(\varnothing)=\varnothing$. A membership test rejects a set
of size greater than $d$ or containing an already fixed coordinate.
Otherwise it tries all labelings with the specified feedback imposed,
at most $2^d$ feasibility queries. The two restrictions can also be
checked for emptiness exactly.

Use either $\Phi(V)=P_\varnothing(\mathcal S(V))$ or
$\Phi(V)=|\mathcal S(V)|$. In both cases $\Phi(V)\ge1$ and
$\Phi(V_0)+\Phi(V_1)\le\Phi(V)$. For the first apply
Lemma~\ref{lem:split}. For the second count the union and extend the
intersection by the current coordinate as in \citet[proof of Lemma~D.8]{hw26}.
Read the nonemptiness bits first. If a side is empty, predict the
other bit regardless of either estimate. For two feasible labels the
ideal rule is
\begin{equation}\label{eq:randapp}
 \PP(\text{predict }1)=
    \left[\frac12+\frac14\log\frac{\Phi(V_1)}{\Phi(V_0)}\right]_{[0,1]} .
\end{equation}
For true bit $i$ the ideal loss is at most
$\frac12\log(\Phi(V)/\Phi(V_i))$, by
$2\sqrt{\Phi(V_0)\Phi(V_1)}\le\Phi(V)$. Clipping preserves this
inequality since the bound is nonnegative. This argument with
$\Phi(V)=|V|$ also proves the upper bound in \eqref{eq:benchmark}.

With both labels feasible, estimate both anew each round. If either
estimate vanishes, guess fairly. Otherwise use \eqref{eq:randapp} with
the estimates, rounding to dyadic mesh at most $T^{-3}$ by algebraic
comparisons. On successful estimates with relative errors
at most $4T^{-4}$, the change before rounding is at most
$\frac14\log((1+4T^{-4})/(1-4T^{-4}))$. Including the two failure
probabilities at most $T^{-3}$ each and the rounding, the total
expected excess is $O(T^{-2})$. For each fixed input the true version
sequence is independent of the learner's guesses, and the per-round
bounds telescope to
\begin{equation}\label{eq:predbound}
                  \EE M_{\mathrm{run}}\le \tfrac12\log\Phi(\HH)+O(T^{-2}).
\end{equation}

\lead{Nonendpoint}
Fix $A>1/2$ and any $\gamma>c(A)$. Choose rational
$c(A)<c<\min\{\gamma,1/4\}$. Choose fixed $m,\eps$ so that
$c+\eps+1/m<\gamma$ and $V_c(1,1)+\eps<2A$.
By \eqref{eq:topmass}, \eqref{eq:envrec} and
Proposition~\ref{prop:est}, the expected loss and log of the hard
query cap are at most
\[
       \tfrac12D'(V_c(1,1)+\eps)+O_*(E),\qquad
       (c+\eps+1/m)D'+o(D'),
\]
respectively, including $O(E)$ in log cost for the $O(T\,2^d)$
overhead factor. Hence we meet $AB$ and $\gamma D$ eventually.
At $A=1$, $\gamma=0.09$, Appendix~\ref{app:one} gives
$1/m<0.09-250/2797<1/1616$. Hence this prescription requires
$m\ge1617$ and $J\ge T^{32380}$. The calculation only constrains our design.

\lead{Endpoint}
Now use Proposition~\ref{prop:count} and $\Phi(\HH)\le F_d(T)$.
When $R\ge4$, successive binomial coefficients downward from $d$
have ratio at most $1/3$, so
\[
                  F_d(T)\le\tfrac32\binom Td
                    \le\frac{3(eR)^d}{2\sqrt{2\pi d}}
\]
by Stirling's inequality. Hence \eqref{eq:predbound} meets even
$\tfrac12\log F_d(T)+T^{-1}<B/2$ eventually. Every target from there
through $B/2$ has exponent $1/4$ by the lower bound below and the
upper limit $1/4+1/m$ for each fixed $m$. Higher precision alone
leaves $\tfrac12\log F_d(T)$ in this analysis.

\lead{Lower bound and consequences}
For $A\ge1/2$ and $0<\gamma<c(A)$, choose $\gamma<c<c(A)$. The
oriented optimal tree of Appendix~\ref{app:value} has total leaf area
$2f(c)>2A$. The lower bound of Appendix~\ref{app:transfer} therefore
exceeds $AB$ eventually since $B/D\to1$. Even if no optimal strategy
exists, the cost infimum is at least $2^{\gamma D}$. This proves Theorem~\ref{th:fixed}
for both oracles, budgets and VC conventions by monotonicity.

If $q/D\to c\in(0,1/4)$, apply the theorem at fixed multiples just
below and just above $f(c)$ to get $\err/B\to f(c)$. For $c\ge1/4$
(including $q/D\to\infty$) use any $A>1/2$ and \eqref{eq:benchmark}.
For $q/D\to0$ every fixed multiple eventually fails. These comparisons
use strict margins on both sides of any infimum.
The convergence of normalized log costs is even uniform in $A\ge1/2$
in \emph{additive} error. On any compact interval use monotonicity
of the finite-size costs and a finite grid for the continuous limit.
On the remaining tail both functions are nonnegative, bounded by
their values at the cutoff, and $c(A)\to0$. This does not give uniform
relative error, since $AB\ge T/2$ requires no queries.

Thus the exponent tolerates signed $o(B)$ perturbations of the target
at fixed $A>1/2$ and nonnegative ones at $1/2$. A reduction can make
the endpoint infeasible, as for $B/2-d\sqrt L$ by \eqref{eq:benchmark}.
Nor can the mistakes themselves be capped on every run at a fixed
multiple below one. Against a fixed tape on the public threshold
product one can always take the opposite branch at each designated
comparison. This defines a valid cut vector. Since there are finitely
many possible cuts, an almost-sure guarantee for each would apply
simultaneously on a full-measure set of tapes.

%% file: budgetupper.tex
\section{Smaller budgets: the upper bound}\label{sec:path}

This proves the upper bound of Theorem~\ref{th:vc}. Put $x=\log(eR)$ and $q=\log(2+Q)$. The design parameters in this appendix are local. We relax the shattering test and weight whole paths. Even a small relative drop in total weight can pay for a mistake. For integral $1\le p\le\min\{d,x\}$ this yields
\begin{equation}\label{eq:algorithm}
  \EE M_{\mathrm{run}}\le C B\,32^p,\qquad
  \log(2+Q_{\mathrm{run}})\le C\{\log(2T)+ B/p^2\}.
\end{equation}

\lead{Common test words}
Draw $m=\lceil100\log(2T)\rceil$ independent fair words of length $T$. Keep these and both constants throughout. Let $V$ denote the current version space and $z$ the next coordinate. For $d_0=\min(T,4d)$ let $\KK(V)$ consist of sets of at most $d_0$ coordinates on which each word agrees with some row of $V$, possibly different for each word. This costs at most $m+2$ feasibility tests with the prefix imposed.

With probability at least $1-1/(4T)$ the cutoff discards nothing simultaneously for every $V\subseteq\HH$. Indeed for $4d<T$, $\HH$ realizes at most a fraction $(4e)^d2^{-4d}\le2^{-d/2}$ of patterns on any $4d$ positions. Raise this to power $m$ and sum over at most $T^{4d}$ choices. On this good event we retain the extension property behind Lemma~\ref{lem:split} \citep[see also][Appendix~B.1]{goel}.
\begin{equation}\label{eq:add}
 S\in\KK(V_0)\cap\KK(V_1)\ \Longrightarrow\
       S\cup\{z\}\in\KK(V),\qquad
       S\in\KK(V_b)\ \Longrightarrow\ z\notin S .
\end{equation}
Match each word on the side given by its own bit at $z$. The second claim uses the constants.

\subsection{Two kinds of progress}
The down-set $K=\KK(V)$ shrinks with $V$. Use levels $0\le i\le p$ and parameters
\[
 r=\lceil d_0/p\rceil,\quad \lambda=\lceil (T/r)^{1/p}\rceil,\quad b_i=\lambda^{i-p},\quad
 H=(1024(p+1))^{16}(1024\lambda)^{16r}.
\]
Start at $(\varnothing,0)$. At $(S,i)$ with $S\in K$, include each coordinate outside $S$ in a pool $A$ independently with probability $b_i$. Put
\[
  \mathcal E_k=\{U\subseteq A: |U|\le k,\ S\cup U\in K\},
   \qquad X=|\mathcal E_r|,\qquad Y=|\mathcal E_{2r}|.
\]
Let $\Psi(S,i)=\EE_A \Psi_A(S,i)$, zero at invalid nodes. If $X>H$, set $\Psi_A=H^4$ and return $\bot$. Otherwise sum these terms over $U\in\mathcal E_{2r}$ to obtain $\Psi_A$.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Condition & Term & Next action\\
\midrule
$|U|\ge r$ & $\Psi(S\cup U,i)^{1/2}$ & Add a block at the current level\\
$|U|<r$, $i<p$ & $\Psi(S\cup U,i+1)^{1/16}$ & Advance to the next level\\
$|U|<r$, $i=p$ & $1$ & Return $S\cup U$\\
\bottomrule
\end{tabular}
\end{center}
Average before taking powers. There are at most $p$ steps of each kind since each block adds at least $r$ points. The empty extension exists and $Y\le X^2$ by splitting extensions in two. Inductively each term is at most $H^2$, so $1\le \Psi_A,\Psi\le H^4$ at valid nodes. Giving overloaded pools \emph{maximum} weight keeps weights nonincreasing as the down-set shrinks.

\lead{Path law}
At each node tilt the pool law by $\Psi_A/\Psi$. Choose a term proportionally to its weight or return $\bot$ on overload. Appendix~\ref{sec:factory} samples this law without computing $\Psi$.

\newpage
\begin{lemma}[A path rarely fails]\label{le:load}
The root returns $\bot$ with probability below $1/32$.
\end{lemma}
\begin{proof}
Write $N_i(S)=\EE X$ for the \emph{unbiased} pool. This is the sum of $b_i^{|U|}$ over all legal extensions of size at most $r$. Call a node large when $N_i(S)>\sqrt H$. The root is small since $(1+b_0)^T\le e^r$. A block step cannot increase $N_i(S)$.

Consider a small node. For each positive integer $l$,
\begin{equation}\label{eq:moment}
       \EE X^l\le 2^{r l(l-1)/2}N_i(S)^l .
\end{equation}
In an ordered list of $l$ extensions, the part of extension $j$ already in the union of the previous ones has at most $2^{(j-1)r}$ choices. Its new part is itself legal, and only those new coordinates need to be paid for in the joint inclusion probability. Summing conditionally on each previous list proves \eqref{eq:moment}. Taking $l=16$ and using $Y\le X^2$ gives
\[
 H^4\PP(X>H)\le2^{120r}H^{-4},\qquad
 \EE[Y\one_{\{X>H\}}]\le2^{120r}H^{-6}.
\]
The first expression bounds the failure probability under the biased pool law since $\Psi\ge1$. The second shows $\Psi\ge\EE Y/2$ since every term has weight at least one and $\EE Y\ge1$.

Only an advance can reach a large child. For each such extension $U$, $N_i(S\cup U)>\sqrt H/\lambda^r$. Multiply by $b_i^{|U|}$ and sum. The resulting pairs of disjoint sets have legal unions of size at most $2r$, each with at most $4^r$ decompositions. Thus
\[
 \sum_{U:\,\text{advance to a large child}} b_i^{|U|}
       \le (4\lambda)^r H^{-1/2}\EE Y .
\]
Each advance term weighs at most $H^{1/4}$. Dividing by $\Psi$ bounds the chance of reaching a large child by $2(4\lambda)^r H^{-1/4}$. Apply the two probability bounds up to the first failure or large node, for at most $2p+1$ visits. Their sum over the visits is below $1/32$ by the choice of $H$.
\end{proof}

\subsection{Paying for a mistake}
Write $\Psi(K)$ for the root weight. For a down-set $K'\subseteq K$, let $P_{\mathrm{lost}}$ be the original probability of a normal terminal set outside $K'$. Then
\begin{equation}\label{eq:drop}
            1-\Psi(K')/\Psi(K)\ \ge\ 32^{-p} P_{\mathrm{lost}}.
\end{equation}
Deletion loses the whole term. A surviving term with power $\alpha$ passes on at least a fraction $\alpha$ of the child's relative loss by $1-t^\alpha\ge\alpha(1-t)$ on $[0,1]$. An overloaded pool loses a nonnegative amount. Averaging relative losses uses exactly the original path law, with at most $p$ factors of each power.

On a normal output $U_*$, predict the unique bit $b$ with $U_*\in\KK(V_b)$ if there is one. Otherwise, or on $\bot$, predict arbitrarily. Let $y$ be the true bit and $K'=\KK(V_y)$. We claim
\begin{equation}\label{eq:vote}
              \PP(\text{wrong normal vote})\le 2 P_{\mathrm{lost}}.
\end{equation}
If the vote is wrong but $U_*$ survives, both sides contain it. By \eqref{eq:add}, append $z$ to the last short extension. The final pool contains all remaining coordinates. If the enlarged extension is still short it gives a lost terminal of equal weight. If it now has size $r$, use all continuations of the resulting block step. They have total weight at least one and all give lost terminals. There can be no failure below this step because the final pool is deterministic and $X$ cannot increase. The images of distinct paths are disjoint. Locate the first block containing $z$, remove $z$ and stop there to reconstruct the original path, including its earlier pools. This compares paths even when several paths give the same set.

\subsection{Cost of producing one path}\label{sec:factory}
At a valid node we implement a trial of success probability $q_S=\Psi(S,i)/H^4$, returning the required path conditional on success. Start with an unbiased pool. Count legal extensions up to size $r$ in increasing index order, pruning an entire branch at an invalid set. Stop on the $(H+1)$st set, succeed and return $\bot$ in this case. Otherwise test the distinct unions of pairs to list the terms. At most $(H+1)(T+1)+H^2$ membership tests suffice. This includes checking every proposed child for validity.

Propose each terminal term with probability $H^{-4}$ and each term of power $\alpha$ with probability $H^{-4(1-\alpha)}$. The sum is at most one. Fail on the unused probability and succeed immediately on a terminal. For a powered term run independent child trials of success probability $q'>0$ until one succeeds, stopping with failure after the $j$th failed trial with probability $\alpha/j$. This is the fractional-power Bernoulli factory of \citet[Algorithm~1]{mendo}. Its success probability is
\[
       \sum_{j\ge0}q'(1-q')^j\prod_{l=1}^j(1-\alpha/l)=(q')^\alpha .
\]
Return the first successful child path. Its conditional law is unchanged. Each proposed term thus contributes its weight divided by $H^4$ to the success probability. Averaging over the pool proves the claim about $q_S$.

Let $C_S$ be the expected cost of one trial. The expected number of child trials in the power factory is $(q')^{\alpha-1}$ since reaching each trial is independent of its fresh tape. Hence $C_S/q_S$ is bounded by the local cost divided by $q_S$ plus a weighted sum of the child ratios. In fact the contribution from a proposal
of probability $\pi$ is $\pi(q')^\alpha(C_{\mathrm{child}}/q')/q_S$
before averaging over the pool. The weights are precisely the conditional probabilities of continuing to those children given success, including the pool choice. They sum to at most one. Success and cost of a trial need not be independent. Since $q_S\ge H^{-4}$, repeating root trials until success costs at most
\[
       D_* = 512(2p+1)(T+1)H^6\lceil\log(2T)\rceil
\]
in expectation. Here each membership test costs at most $m+2$ calls,
and the constant allows an extra charge of one per trial. All proposal
probabilities and continuation coins are rational, since $H$ is a
sixteenth power. They can be sampled almost surely with fair coins.
Testing validity first matters because the factory would have infinite mean cost on an impossible child.

\subsection{The cap and the choice of levels}\label{sec:pathcap}
On each round take $\lceil64\log(2T)\rceil$ independent votes given the fixed test words and current prefix. Charge at least one call per trial, cut off at $\lceil8D_*\rceil$ and let timeouts vote arbitrarily. When the root's relative loss is below $32^{-p}/32$, a single vote has error probability at most $1/32+2/32+1/8<1/4$ by Lemma~\ref{le:load}, \eqref{eq:drop}, \eqref{eq:vote} and Markov. Hoeffding's inequality bounds majority error by $(2T)^{-8}$. There are at most $128\cdot32^p\ln H$ other rounds by telescoping the log weight. Bad test words cost at most $1/4$ in expectation. Each vote needs at most $2(m+2)$ additional calls to test the two sides.

Since $r\le5d/p$, $p\le x$ and $T/r\le pT/d$, we have $\log H=O(\log(2T)+B/p^2)$ and $\log(2T)\le B$. This proves \eqref{eq:algorithm}. To meet budget $Q$, take $p=\lceil\sqrt{4CB/q}\rceil$ with $C$ from \eqref{eq:algorithm}. For $C_0$ sufficiently large, $p\le d$ since $B\le 2d\log(2T)$. If $p>x$, use the trivial bound $T$ instead. Otherwise $C(\log(2T)+B/p^2)\le q$ after increasing $C_0$.
When $p\le x$, \eqref{eq:algorithm} gives
$\log(1+\err/B)=O(1+\sqrt{B/q})$, and $T$ always gives $O(x)$.
When $p>x$, we have $x=O(1+\sqrt{B/q})$ and the latter bound alone suffices.

%% file: budgetlower.tex
\section{Smaller budgets: the lower bound}\label{app:smalllower}

For the lower bound of Theorem~\ref{th:vc}, depth may grow. We will
keep a second moment bounded throughout, instead of paying for the
number of rows in a deep subtree. We use the same reference experiment
as in Appendix~\ref{app:join}. In this appendix put $x=\log(eR)$,
$x_0=\log R$ and $q=\log(2+Q)$.

\subsection{Reducing a moment at constant expansion}\label{app:boost}

Say a random table has parameter $a_0$ relative to a law $\nu$ on
rows if for every fixed strict linear score the winner has density
$\rho$ with $\int \rho^2\,\dd\nu\le2^{a_0}$. A fixed table has
parameter the log of its size relative to its uniform row law.

\begin{lemma}\label{le:mask}
Independently of the table--target pair, place its $t$ columns in order
on a uniform $t$-subset $S$ of $15t$ positions, fill the rest with zeros
and flip a fresh uniform mask shared by all rows and the target.
The result has parameter $a_0/8$ relative to the uniform cube. The
new target is marginally uniform.
\end{lemma}
\begin{proof}
Fix $S$ and a strict score. The mask off $S$ contributes a common
additive term and is independent of the winner selection. Use signs
for bits and write $\rho_\sigma$ for the density of the inner winner
relative to $\nu$ with weights adjusted to the mask $\sigma$ on $S$.
Because the mask is independent of the inner problem, the resulting
density relative to fair bits on $S$ is
\[
       f_S(y)=\sum_z\nu(z)\rho_{y\odot z}(z),
       \qquad
       \EE_y f_S(y)^2\le\EE_\sigma\sum_z\nu(z)\rho_\sigma(z)^2
                                 \le2^{a_0}.
\]
Indeed only the mask $y\odot z$ sends $z$ to $y$ (coordinatewise
product), and the inequality is Jensen's. Interpolate with the unit
$L^1$ norm to get $\|f_S\|_{16/15}\le2^{a_0/16}$. Apply
\eqref{eq:momentmix} with $v=2,w=16$. The target is uniform by masking.
\end{proof}

A further independent ordered placement in a larger block, with zero
padding, preserves this bound relative to the corresponding sparse
law, by the support argument following \eqref{eq:momentmix}. For either
embedding, a simulator samples its maps and flips, handles padding
labels locally and needs at most one pulled-back call per outer query.

\subsection{Iterating at constant inner expansion}\label{sec:repeat}
Fix an integer hard cap $K$. Both children are random. Give them length $t$ and parameter at most $2a$ for an integer $a\ge4$. Embed both with expansion 15. Keep the left output of length $W=15t$. Give the right output the additional sparse placement of length $\lceil W2^{2a/r}\rceil$ for an integer $r\ge1$. Join by \eqref{eq:compose} with $2^a$ draws from the sparse law.

\lead{Two invariants}
Relative to the product of the left uniform law and the sparse law, the parent has parameter at most $2a$. Each embedded child has parameter at most $a/4$. The comparison winner has density at most $2^a$ pointwise, hence squared norm at most $2^a$. The product winner has squared norm at most $2^{a/4+a}$ by independence. The exceptional winner has squared norm at most $2^{a/4}$ since the left target is uniform and independent of the right problem. The union winner density is bounded by the sum of these two densities and $2(2^{a/4+a}+2^{a/4})\le2^{2a}$. By Lemma~\ref{size:exchange} with $v=2$ the discrepancy probability at a join is at most
\begin{equation}\label{eq:leak}
                       \Delta=K\,2^{-3a/8}.
\end{equation}

Except with probability at most $(T2^{-a})^r$ when the length fits, $\vc(C)<2r$. Indeed shattering $2r$ positions requires at least $r$ rows with ones on the same $r$ positions. The union bound gives $(T2^a)^r2^{-2ar}$. The parent dimension then exceeds the larger child dimension by at most $2r$. For a shattered set meeting the left block fix labels differing from the exceptional prefix. For a purely right set use $\vc(C\cup F)\le\vc(C)+\vc(F)+1$.
Indeed on $n=\vc(C)+\vc(F)+2$ positions, the two Sauer--Shelah
bounds sum to less than $2^n$ by binomial symmetry.

\subsection{Depth, length and dimension for Theorem~\ref{th:vc}}\label{sec:lower-scales}
The full-information lower bound \eqref{eq:benchmark} suffices for $x_0=\log(T/d)<8$. Otherwise put
\[
 K=\lceil T^3(1+Q)\rceil,\quad a=\lceil64\log(2TK)+d/x_0\rceil,\quad
 v=dx_0/a,\quad J=\lfloor\sqrt v/256\rfloor .
\]
Thus $v\le\min(d,x_0^2)$ and $\sqrt v\asymp\min\{x,\sqrt{B/(q+\log(2T))}\}$. For $J=0$ use \eqref{eq:benchmark}. For $J\ge1$ take $r=\lfloor d/(8J)\rfloor$, $k=\lfloor d/2\rfloor$, $\ell=\lfloor x_0/8\rfloor$.

Start each leaf with $k$ independent threshold chains of depth $\ell$. Its $k\ell$ designated comparisons cost $k\ell/2$ mistakes in expectation. The table has parameter $k\ell\le dx_0$ relative to its uniform row law. Apply Lemma~\ref{le:mask} with expansion 15 a total of $\lceil\log_8 v\rceil$ times at each leaf to bring its parameter down to $a$. At each of $J$ levels combine independent copies as above. The length $t_J$ satisfies
\[
 \log(t_J/d)\le x_0/8+4\lceil\log_8 v\rceil
                   +J\log 60+32J^2a/d\le x_0/2
\]
since $r\ge d/(16J)$ and $x_0\ge256$. Good comparisons give dimension at most $k+2rJ\le3d/4$. To attain exactly $d$, append a flag and a disjoint $d$-cube. Old rows are zero on new positions. Cube rows have flag one and are zero on old positions. The old projection gains at most one row, raising its dimension by at most one. No mixed pair or pair involving the flag is shattered. Pad with zeros. One original call simulates any query and the target stays in the old part.

Truncate before call $K+1$. Induct on the unconditioned construction, then discard bad comparisons and restore the policy on legal inputs. Averaging over inputs gives a worst-input expected loss fraction on the $k\ell 2^J$ designated positions of at least
\[
           \tfrac12-2^J\Delta-2^J(T2^{-a})^r-Q/K\ \ge\ \tfrac14 .
\]
Thus some fixed input costs $\Omega(B2^J)$ mistakes. This proves the lower bound in Theorem~\ref{th:vc}.

%% file: comparisons.tex
\section{What a uniform mask can reveal}\label{app:contrast}

Two observations explain the choice to change both the comparison
set and the embedding in \eqref{eq:compose}.

\lead{Dimension in one construction of Wu}
Consider specifically the sequence in the proof of
\citet[Theorem~8.1(b)]{wu}. Write $J$ for its depth,
$a=\lceil J(\log(4J))^2\rceil$ for the initial cube dimension and
$B_W$ for the least odd integer at least $64J$. With two copies at
each join, $t_0=a$, $t_j=(1+B_W)t_{j-1}$ and $T=t_J$.
Following only the product branch of Wu's (20) leaves the subtable
\[
                  \bx^a\times C_1\times\cdots\times C_J .
\]
Indeed the left copy is retained in full at each join. Its new
comparison factor has $2^a$ words on $D_j=B_Wt_{j-1}$ fresh
coordinates \citep[Sections~6.1--6.2]{wu}.

Set $r=a-2-\lceil2\log(T+1)\rceil$, positive for large $J$ since
$\log T=\Theta(J\log J)$. Any assignment on $r$ of these coordinates
defines a strict affine halfspace (more than $r-1/2$ agreements).
Its cube mass satisfies
\[
          2^{-r}\ge 4(T+1)^2 2^{-a}>2(D_j+1)^2 2^{-a}.
\]
Thus Wu's Lemma~4.1 makes $C_j$ shatter every such set. Disjointness
of the blocks gives, for $N$ distinct rows,
\[
             a+Jr\le\vc(\HH)\le\log N\le a+J\log(1+2^a).
\]
The product inclusion holds even with overlaps. The last inequality
is tight on Wu's no-overlap event by his (32). Therefore
$\log N-\vc(\HH)=O(J\log T)$ and $\vc(\HH)/\log N\ge1-O(1/\log J)$.
Enumerating these tables thus takes at most
$2TN=T\,2^{(1+o(1))\vc(\HH)}$ calls \citep[Remark~10.2]{wu}.
The dimension calculation concerns these particular tables.

\lead{Reducing just the comparison dimension}
Use just the set identity in \eqref{eq:compose}, with $u\in G$, $z\in F$
and a fixed, known boundary. Suppose $\vc(C)\le d$ with $d\ge1$,
the right length is at least $4d$, and the right target $z$ is
uniform on its cube given $C$. Before observing any labels
we can recover $u$ with probability at least $1-(e/4)^d$ in
$O(T+2^{4d})$ feasibility calls, without knowing any of the three tables.

Test both values at each left position. If every bit is forced we have
$u$. Otherwise fix a position where both values occur. Enumerate all
patterns on the first $4d$ right coordinates. For each pattern ask
whether it extends with each of the two values at that position.
If exactly one is possible, the pattern misses $C$, since a match in
$C$ would allow all of $G$. Every extension now has prefix $u$.
Read it bit by bit with the pattern imposed and stop.

Guess arbitrarily if no certificate appears. Failure implies that the
projection of $z$ occurs in $C$. Given $C$ this event has probability
at most $2^{-4d}F_d(4d)\le(e/4)^d$ by Sauer--Shelah. Uniformity given $C$ matters.
For example, fix a two-row $G$ and draw $u$ uniformly from it,
independently of a uniform $z$. With $C=F=\{z\}$ the table is
$G\times\{z\}$ and gives no information about $u$. Conditioning on
a further event also requires rechecking the probability bound.

%% file: roadmap.tex
\section{Proof map and a two-level cost calculation}\label{app:map}

\noindent
\begin{tikzpicture}[
    x=1pt,y=-1pt,
    cell/.style={draw=black!65,rounded corners=2pt,line width=.5pt,
       inner sep=0pt,align=center,minimum width=135pt},
    band/.style={cell,fill=black!5,minimum width=429pt,minimum height=27pt},
    route/.style={line width=.65pt,-{Stealth[length=4.5pt,width=4.5pt]}}]
\node[band] (top) at (215,0)
  {\textbf{Split} \eqref{eq:split}\quad $(x,y)\to(x-s,y),(x,y-t)$\qquad
   $st=c\in(0,1/4)$\qquad $V=cW(1/c)$};
\node[cell,minimum height=46pt] (hide) at (68,52)
  {\textbf{Hide the second task}\\Screen the embedding\\Add the leaf losses};
\node[cell,minimum width=282pt,minimum height=46pt] (merge) at (288.5,52)
  {\textbf{Reverse the split}\quad Lemma~\ref{lem:merge}\\
   Merges bound the initial log potential \eqref{eq:envrec}, \eqref{eq:topmass}\\
   Lemma~\ref{lem:split} pays for prediction with $P$};
\node[cell,minimum height=52pt] (actual) at (215,117)
  {\textbf{Accuracy via $P$}\\ Lemma~\ref{lem:tail} controls tails\\
   \ref{app:conf} brackets estimates};
\node[cell,minimum height=52pt] (compare) at (362,117)
  {\textbf{Cost via $P^*$}\\ Lemma~\ref{lem:price} prices prefixes\\
   \ref{app:bill} bounds clipped work};
\node[cell,minimum height=52pt] (lower) at (68,185)
  {\textbf{Fixed inputs}\quad\ref{app:transfer}\\
   $0<\gamma<c$ forces loss\\$\ge (V/2-o(1))D$};
\node[cell,minimum height=52pt,minimum width=282pt] (root) at (288.5,185)
  {\textbf{Meet only at the root}\quad\ref{app:couple}\\
   \eqref{eq:rootgap} and shared tapes give Proposition~\ref{prop:est}\\
   Any rate above $c$ suffices for loss $VB/2$ (\ref{app:finish})};
\node[band] (goal) at (215,240)
  {\textbf{Bracket the rate} \ (\ref{app:finish})\qquad $q/D\to c\ \Longrightarrow\
        \err(T,d,Q)/B\to V/2$};
\draw[route] (68,13.5) -- (hide.north);
\draw[route] (288.5,13.5) -- (merge.north);
\draw[route] (hide.south) -- node[fill=white,inner sep=4pt,align=center]
  {At most $2^{\gamma D}$ calls\\in expectation} (lower.north);
\draw[route] (215,75) -- (actual.north);
\draw[route] (362,75) -- (compare.north);
\draw[route] (actual.south) -- (215,159);
\draw[route] (compare.south) -- (362,159);
\draw[route] (lower.south) -- (68,226.5);
\draw[route] (root.south) -- (288.5,226.5);
\end{tikzpicture}

\lead{Two levels of \eqref{eq:bill}}
To illustrate the charges, return to p.~\pageref{eq:three} with $m=4$,
$d=4h$, $c=1/64$, $\eps=1/8$. Take disjoint $h$-blocks $U_1,U_2$ \emph{inside} the special $d$-set,
leaving $2h$ free positions. The letters $1,1$ are free with powers
$9/8,35/32$. Write $z_i^*$ for the log of $P^*$ after $i$ blocks.
Use root guess $g$, floors $p_1,p_2$ and child guess $g_1\ge p_1$.

Track the second term of \eqref{eq:bill} for $\mathcal R=\EE\min(1,Q'/H)$.
A child's tape is independent of its inclusion, so multiply its
unconditional charge by the bound from \eqref{eq:thin}. Suppress polynomial factors including $2J$ as in
\ref{app:bill}. At fixed $U_1$, sum over \emph{all} legal $U_2$ by \eqref{eq:branchsum}.
\[
 \sum_{U_2}
 \underbrace{2^{32(p_2-g_1)/35}}_{\text{sampling bound}}\,
 \underbrace{2^{32(z_2^*-\tau-p_2)/35}}_{\text{child charge term}}
 \le 2^{32(z_1^*-\tau-g_1)/35}.
\]
Clip this term at one before changing powers in $\mathcal R$. For $x=z_1^*-\tau-g_1$,
\[
 \min(1,2^{32x/35})\le 2^{8x/9}\le 2^{8(z_1^*-\tau-p_1)/9}.
\]
At $x=315/8$ the clip reduces $2^{36}$ to one before comparison with
$2^{35}$. Sum over child bins, guesses and repetitions. Now cancel
$p_1$ and sum over $U_1$ using \eqref{eq:branchsum}.
\[
 \sum_{U_1}2^{8(p_1-g)/9}\,2^{8(z_1^*-\tau-p_1)/9}
       \le 2^{8(z_0^*-\tau-g)/9}.
\]
At the root clip again to switch to $\Gamma$. By \eqref{eq:charge}
the $\mathcal N$ term in \eqref{eq:bill} joins this bound or pays for
unions via $p_w$. We never condition on a child succeeding.

%% file: main.bbl
\begin{thebibliography}{99}
\raggedright
\bibitem[Attias et~al.(2025)Attias, Hanneke, and Ramaswami]{ahr} I.~Attias, S.~Hanneke and A.~Ramaswami.
\href{https://papers.neurips.cc/paper_files/paper/2025/file/6d8452744e2dd26f3dfcba34cff6e06e-Paper-Conference.pdf}{Tradeoffs between Mistakes and ERM Oracle Calls in Online and Transductive Online Learning}.
\emph{Advances in Neural Information Processing Systems} 38, 2025.

\bibitem[Br\^anzei and Peres(2018)]{bp}
S.~Br\^anzei and Y.~Peres.
\href{https://arxiv.org/pdf/1807.11169v2}{Online Learning with an Almost Perfect Expert}.
arXiv:1807.11169v2, 2018. \href{https://doi.org/10.1073/pnas.1818908116}{Journal version}, 2019.

\bibitem[Chase et~al.(2025)Chase, Hanneke, Moran, and Shafer]{chms}
Z.~Chase, S.~Hanneke, S.~Moran and J.~Shafer.
\href{https://proceedings.neurips.cc/paper_files/paper/2025/hash/df59090e951681e0f98d40f131c4b628-Abstract-Conference.html}{Optimal Mistake Bounds for Transductive Online Learning}.
\emph{Advances in Neural Information Processing Systems} 38, 2025.

\bibitem[Dell et~al.(2024)Dell, Lapinskas, and Meeks]{dlm}
H.~Dell, J.~Lapinskas and K.~Meeks.
\href{https://doi.org/10.4230/LIPIcs.ICALP.2024.54}{Nearly Optimal Independence Oracle Algorithms for Edge Estimation in Hypergraphs}.
\emph{ICALP}, LIPIcs 297, article 54, 2024.
\href{https://arxiv.org/pdf/2211.03874v2}{Full version with Theorem~1}.

\bibitem[Eden et~al.(2020)Eden, Ron, and Seshadhri]{ers}
T.~Eden, D.~Ron and C.~Seshadhri.
\href{https://doi.org/10.1137/1.9781611975994.89}{Faster Sublinear Approximation of the Number of $k$-Cliques in Low-Arboricity Graphs}.
\emph{SODA}, 2020. \href{https://arxiv.org/pdf/1811.04425}{Preprint with Definitions~4.2--4.3}.

\bibitem[Goel et~al.(2023)Goel, Hanneke, Moran, and Shetty]{goel}
S.~Goel, S.~Hanneke, S.~Moran and A.~Shetty.
\href{https://proceedings.neurips.cc/paper_files/paper/2023/hash/1967f962c7c2083618236d80eeb9d1ac-Abstract.html}{Adversarial Resilience in Sequential Prediction via Abstention}.
\emph{Advances in Neural Information Processing Systems} 36, 2023.

\bibitem[Hanneke and Wang(2024)]{hw24} S.~Hanneke and H.~Wang.
\href{https://papers.neurips.cc/paper_files/paper/2024/file/5e5d6f9ac33ba9349ba7b2be9f21bad9-Paper-Conference.pdf}{A Theory of Optimistically Universal Online Learnability for General Concept Classes}.
\emph{Advances in Neural Information Processing Systems} 37, 2024.

\bibitem[Hanneke and Wang(2026)]{hw26} S.~Hanneke and H.~Wang.
\href{https://proceedings.mlr.press/v306/hanneke26b.html}{Universal Multiclass Transductive Online Learning}.
\emph{Proceedings of ICML}, PMLR 306, 40353--40377, 2026.
\href{https://arxiv.org/pdf/2605.30479}{Preprint with Lemma~D.8}.

\bibitem[Hanneke et~al.(2023)Hanneke, Moran, and Shafer]{hms}
S.~Hanneke, S.~Moran and J.~Shafer.
\href{https://proceedings.neurips.cc/paper_files/paper/2023/hash/3e32af2df2cd13dfbcbe6e8d38111068-Abstract-Conference.html}{A Trichotomy for Transductive Online Learning}.
\emph{Advances in Neural Information Processing Systems} 36, 2023.

\bibitem[Kakade and Kalai(2005)]{kk} S.~Kakade and A.~Kalai.
\href{https://papers.nips.cc/paper_files/paper/2005/file/17693c91d9204b7a7646284bb3adb603-Paper.pdf}{From Batch to Transductive Online Learning}.
\emph{Advances in Neural Information Processing Systems} 18, 2005.

\bibitem[Li(2026)]{li} X.~Li.
\href{https://arxiv.org/pdf/2609.10196}{An Exponential Deterministic--Randomized Gap in ERM-Oracle Complexity for Thresholds on an Unknown Order}.
arXiv:2609.10196, 2026.

\bibitem[Littlestone(1988)]{lit} N.~Littlestone.
\href{https://ai.stanford.edu/~pabbeel/depth_qual/littlestone1988.pdf}{Learning Quickly When Irrelevant Attributes Abound: A New Linear-Threshold Algorithm}.
\emph{Machine Learning} 2, 285--318, 1988.

\bibitem[Mendo(2019)]{mendo}
L.~Mendo.
\href{https://doi.org/10.1016/j.spa.2018.11.017}{An asymptotically optimal Bernoulli factory for certain functions that can be expressed as power series}.
\emph{Stochastic Processes and their Applications} 129(11), 4366--4384, 2019. \href{https://arxiv.org/pdf/1612.08923v5}{Preprint with Algorithm~1}.

\bibitem[Sauer(1972)]{sauer} N.~Sauer.
\href{https://www.sciencedirect.com/science/article/pii/0097316572900192}{On the Density of Families of Sets}.
\emph{Journal of Combinatorial Theory, Series A} 13, 145--147, 1972.

\bibitem[Shelah(1972)]{shelah} S.~Shelah.
\href{https://msp.org/pjm/1972/41-1/pjm-v41-n1-p21-p.pdf}{A combinatorial problem; stability and order for models and theories in infinitary languages}.
\emph{Pacific Journal of Mathematics} 41, 247--261, 1972.

\bibitem[Wu(2026)]{wu} C.~Wu.
\href{https://arxiv.org/abs/2611.28757v2}{The Complexity of Oracle-Efficient Realizable Transductive Learning}.
arXiv:2611.28757v2, 2026.
\end{thebibliography}
